\documentclass[12pt,a4paper]{article}
\usepackage[textwidth=142mm,textheight=221mm,headheight=16pt,headsep=8mm,footskip=13mm,centering]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage{tikz,fancyhdr}
\definecolor{ink}{RGB}{23,54,83}
\definecolor{sea}{RGB}{0,99,95}
\definecolor{rust}{RGB}{164,64,29}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Almost Commuting Matrices in the Rank Metric},pdfauthor={David Ganz},pdfsubject={Finite repairs over arbitrary fields and the dimensions of plane representations},pdfkeywords={Rank metric, almost commuting matrices, rank stability, plane curves, closed points, polynomial equations}}
\newtheorem{main}{Theorem}

\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{prop}[thm]{Proposition}
\theoremstyle{definition}

\numberwithin{equation}{section}

\newcommand{\eps}{\varepsilon}
\newcommand{\PP}{\mathcal P}

\newcommand{\W}{\mathcal W}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\A}{\mathcal A}

\newcommand{\ceil}[1]{\lceil #1\rceil}

\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\nul}{null}
\DeclareMathOperator{\codim}{codim}

\DeclareMathOperator{\GL}{GL}

\DeclareMathOperator{\Span}{span}
\DeclareMathOperator{\lc}{lc}

\allowdisplaybreaks[2]
\pdftrailerid{}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}Almost Commuting Matrices\\[3pt]in the Rank Metric\par}
\medskip
{\large\color{sea}Finite repairs over arbitrary fields and the\\ dimensions of plane representations\par}
\bigskip
{\large David Ganz\par}
\smallskip
December 2026
\end{center}
\begin{abstract}
For every $\eps>0$ there is a $\delta>0$ such that, over every
field and in every dimension $n$, two matrices whose commutator
has rank at most $\delta n$ can be made to commute by changing
each by rank at most $\eps n$. The replacements have the original
size and preserve invertibility of either input whenever present.
Over every field there are examples for which the
minimum of the larger normalized change is exactly one fourth
of the square root of the defect.

We give a finite proof with an explicit recursive modulus.
It also corrects polynomial equations and invertibility conditions
in two commuting variables on a subspace of small codimension.
For a nonempty plane locus over a fixed field, correction in
the original dimension for all sizes is equivalent to the closed
point degrees having greatest common divisor one.

The proof separates common kernels of univariate polynomials
before packing independent arrays along an irreducible curve.
On its nilpotent thickenings a single independence test across
all chain lengths controls the lifts. Finite quotient algebras
close the arrays with a small loss at their boundaries.
\end{abstract}
\clearpage
\tableofcontents

\section{The pair problem}\label{sec:intro}

Write $M_n(F)$ for the square matrices over a field $F$, with
$n\ge1$. The normalized rank distance
\[
 d_n(S,T)=\frac{\rk(S-T)}n
\]
measures the least relative codimension of a subspace on which
$S$ and $T$ agree. If $A,B$ have a small commutator, the two
products $AB$ and $BA$ agree on a large space. That space may
move under both $A$ and $B$. We want to change the two maps
on few dimensions so that the relation holds everywhere.

\begin{main}[Commuting pairs]\label{thm:A}
For every $\eps>0$ there is a $\delta>0$ with the following
property for all $F,n$ and $A,B\in M_n(F)$. If
\[
 d_n(AB,BA)\le\delta,
\]
there exist $A',B'\in M_n(F)$ satisfying
\[
 A'B'=B'A',\qquad
 \max\{d_n(A,A'),d_n(B,B')\}\le\eps.
\]
When $A$ is invertible we can require $A'$ to be invertible.
When $B$ is invertible we can require $B'$ to be invertible.
Both requirements hold simultaneously.
\end{main}

For invertible matrices, multiplication by $A^{-1}B^{-1}$
on the right gives
\[
 d_n(AB,BA)=d_n(ABA^{-1}B^{-1},I).
\]
Thus Theorem~\ref{thm:A} gives stability for the presentation
$\langle a,b\mid aba^{-1}b^{-1}=1\rangle$ of $\Z^2$ in
$\GL_n(F)$ with the normalized rank metric. The quantifiers
allow the field to vary with the size. Neither matrix need
have any eigenvalue in the ground field.

\subsection{Questions and comparisons}

Glebsky and Rivera \cite[\S1]{GR} asked the unrestricted
two-matrix question over the complex field. Their work also
explains a difficulty with keeping one input fixed. A matrix with simple
spectrum may have a second matrix far from its centralizer
even though their commutator has small rank. We return to this
distinction in Section~\ref{sec:examples}.

Arzhantseva \cite[Question 2, p.~1035]{Arz} asked for
invertible approximants to almost commuting invertible matrices
in the rank metric. Theorem~\ref{thm:A} answers the question
for pairs. The result makes no assertion for three or more
arbitrary input matrices.

Elek and Grabowski \cite[Theorem 1 and Remark 2]{EG} obtained a
stability theorem over $\mathbb C$ for fixed finite tuples whose
entries are each unitary or self-adjoint. Their method constructs
large sums of spaces generated by short words and replaces the
operators by multiplication on suitable models. Here too we use
spaces generated by words. The issue addressed by our construction
is the possibility of independent nilpotent layers in the absence
of an adjoint hypothesis. Even an exactly commuting pair on a
large module killed by two small powers may have complicated
indecomposable summands. We retain the action on a large part
of such a module. On a curve, where a single equation accounts
for the long chains, we build the replacement one chain at a time.

Bauer, Blachar and Greenfeld \cite{BBG} developed rank stability
for polynomial systems with a convention allowing a change of
matrix size. In particular their Theorem~5.1 proves rank stability
of finite-dimensional associative algebras. We use an elementary
finite-dimensional argument of the same kind on the parts with
two independent univariate relations. The other parts of the
proof concern positive-dimensional supports. The distinction
between correction on a large subspace and correction in the
original dimension is substantial even for a quadratic equation
in one matrix.

For permutations in normalized Hamming distance, Arzhantseva
and P\u{a}unescu \cite{AP} proved stability of commutation and
Becker and Mosheiff \cite[Theorems 1.16 and 1.17]{BM} obtained
polynomial stability for finitely generated abelian groups and
lower bounds on the degree. The metric and target class both
matter here. In our lower bound the input can be chosen to be a
pair of permutation matrices, while every pair of commuting
linear maps is allowed as a competitor.

\subsection{A quantitative obstruction}

For a pair let $\Delta=d_n(AB,BA)$ and let $R(A,B)$ denote the
minimum of the larger of the two changes over all commuting
pairs of the original size. The minimum exists because the
possible ranks are integers in a finite range.

\begin{main}[Lower examples]\label{thm:B}
Over every field and for every integer $m\ge1$ there are
invertible matrices of size $4m^2$ with
\[
 \Delta=\frac1{m^2},\qquad
 R(A,B)\ge\frac1{4m}=\frac14\sqrt{\Delta}.
\]
For permutation matrices the constant $1/4$ can be approached
from below, over every field, with $\Delta\to0$.
\end{main}

The example uses a shift with one exceptional crossing. Small
rank of the commutator counts changes in the crossing rule.
Long powers detect the rule on a positive proportion of all
positions. Theorem~\ref{thm:B} and the balanced examples of
Corollary~\ref{cor:balanced} bound the possible rate in
Theorem~\ref{thm:A}. Our upper modulus, specified by finite
recursions below, is much smaller as a function of the requested
accuracy than the quadratic scale permitted by these examples.

\subsection{The main device}

Consider the ordered orbit of $v$ under $A$ and $B$. If monomials
in a large rectangle act independently on many choices of $v$,
then inside each rectangle the actions look like shifts. A
polynomial kernel of large dimension is the obstruction to
finding the next rectangle by linear independence. An
irreducible factor $p$ then acts with large kernel. We want to
use that kernel to find a simpler family of arrays.

On an irreducible curve $p(x,y)=0$, choose the variables so that
$d=\deg_y p>0$. The monomials
\[
 x^a y^b,\qquad 0\le a<L,\quad 0\le b<d
\]
are linearly independent modulo $p$. If some combination has
large kernel on the kernel of $p$, elimination produces two
short univariate relations there. We therefore separate such
simultaneous kernels first. This leaves enough independence for
packing, but there is still a problem. The kernel of $p$ can
have no nearly invariant complement of the required accuracy.
Passing to a suitable power $p^J$ solves the complement problem
at the expense of introducing all the intermediate layers.

Put $P=p(A,B)$. For each $j$ the vectors
\[
 P^{j-1}v,\qquad v\in\ker P^j,
\]
lie at the bottom of chains of length $j$. Beginning with the
longest chains, we pack monomial arrays into these bottom
spaces, requiring independence from \emph{all} earlier bottom
arrays. This gives a simultaneous lifting argument. A dependence
of lifted vectors, after applying the largest useful power of
$P$, would be a dependence at the bottom. The same restriction
that guarantees independence also gives the dimension count for
the lifted family.

The closure of a chain of length $j$ uses a quotient by
$(g(x),p^j)$ with $g$ chosen carefully. At the top $y$-row
a nonconstant leading coefficient of $p$ makes direct reduction
by $p$ unreliable in a finite rectangle. Multiplying the comparison
vectors by this leading coefficient before testing agreement
costs only a bounded strip. The proof works over small finite
fields because $g$ can be constructed without choosing distinct
scalars.

\section{Plane systems and their dimensions}\label{sec:plane}

The proof of Theorem~\ref{thm:A} permits additional polynomial
constraints. We state the more general result here, including
the precise role of the size of a representation.

\subsection{Ordered evaluation and defects}

Let $F$ be any field. A plane system $\PP$ consists of a finite
list $h_1,\ldots,h_s$ in $F[x,y]$ and one more polynomial $u$
in that ring. An exact model on a finite-dimensional $F$-space
is a commuting pair $(X,Y)$ for which
\[
 h_i(X,Y)=0\quad (1\le i\le s),\qquad u(X,Y)\text{ is invertible}.
\]
The empty list of equations is allowed, and $u=1$ gives no
extra condition. For a general pair $(A,B)$ write
\[
 f[A,B]=\sum_{a,b} f_{ab} A^a B^b,\qquad
 f(x,y)=\sum_{a,b} f_{ab} x^a y^b .
\]
Square brackets on a polynomial indicate this particular
ordering. We use $[A,B]=AB-BA$ for the commutator alone.

The \emph{absolute defect} of the pair is
\begin{equation}\label{eq:defect}
 r_{\PP}(A,B)=
 \max\left\{\rk[A,B],\ \max_i\rk h_i[A,B],\ \nul u[A,B]\right\},
\end{equation}
where $\nul$ is the dimension of the kernel, and the empty
maximum is zero. Divide by $n$ to get the normalized defect in
dimension $n\ge1$. We take $D\ge1$ to be an integer bound on
the total degrees, including that of $u$. Zero polynomials are
allowed.

For a finite family of unit conditions use their product as
$u$. In an exact model this is equivalent to all the individual
conditions. For an approximate model, the change of ordering
and the passage from separate nullities to the nullity of the
product have explicit costs given in
Section~\ref{sec:rank}. These costs involve the sum of the
degrees and the number of factors.

\subsection{Correction on a large subspace}

If $M\subset V$ is a subspace and $(X,Y)$ acts on $M$, use the
inclusion $M\hookrightarrow V$ to compare $X$ with $A|_M$ and
$Y$ with $B|_M$. Thus the ranks of the differences count even
the parts of the original images outside $M$. Write
\[
 \mathcal E_V(M,X,Y)=\codim_V M+
 \max\{\rk(A|_M-X),\rk(B|_M-Y)\},
\]
where the input $(A,B)$ is understood. We will also use the zero
model on the zero space, with cost $\dim V$.

\begin{main}[Finite correction]\label{thm:C}
For integers $D\ge1$ and $K\ge16$ there is a positive rational
number $\delta(D,K)$, given by the recursion in
Section~\ref{sec:scales}, with the following property.
Suppose all degrees of $\PP$ are at most $D$ and
\[
 r_{\PP}(A,B)\le\delta(D,K)n,\qquad n=\dim V\ge1.
\]
There is an exact model $(X,Y)$ of $\PP$ over $F$ on some
$M\subset V$ with
\[
 \mathcal E_V(M,X,Y)\le 8n/K .
\]
The bound is independent of $F$, the coefficients, the number
of equations, and $n$.
\end{main}

The constant $8$ leaves room in the estimates. The point
of the recursion is the uniform positive threshold and its
dependence on $D,K$. The dimension of $M$ can be very close
to $n$ while $M$ fails to be invariant for either original
matrix.

\begin{cor}[A rational admissible point]\label{cor:rational}
Suppose that $(a,b)\in F^2$ satisfies $h_i(a,b)=0$ for every
$i$ and $u(a,b)\ne0$. Under the hypotheses of
Theorem~\ref{thm:C} there is an exact model on $V$ with both
changes of rank at most $8n/K$.
\end{cor}

\begin{proof}
Choose any complement of $M$. On this complement use
multiplication by $a$ and by $b$, respectively. The rank of
each difference on the complement is at most its dimension.
Adding this contribution gives precisely the stated bound.
\end{proof}

\begin{proof}[Deduction of Theorem~\ref{thm:A} from Theorem~\ref{thm:C}]
Take $K\ge\max\{16,8/\eps\}$ and $\delta=\delta(2,K)$.
Use no equations and take $u$ to be the product of those
coordinates for which the corresponding input is invertible.
Thus $u$ is one of $1,x,y,xy$, and $u[A,B]$ is invertible.
The point $(1,1)$ is admissible in every case.
Corollary~\ref{cor:rational} applies.
\end{proof}

\subsection{When can one keep the size?}

Define the dimension set
\[
 S(\PP)=\{0\}\cup
 \{n\ge1:\PP\text{ has an exact model of dimension }n\}.
\]
It is an additive submonoid of the nonnegative integers.
Write
\[
 \A_\PP=F[x,y,u^{-1}]/(h_1,\ldots,h_s).
\]
Here $u^{-1}$ means localization, equivalently adjoining
$z$ with $zu=1$. We allow the zero algebra. The models are
the finite-dimensional unital $\A_\PP$-modules. The
\emph{closed points} are the maximal ideals of this algebra,
with degree the dimension over $F$ of the corresponding residue
field. We will give elementary proofs of the degree facts needed
below. Call the system nonempty if there is a solution in some
extension field, with $u$ nonzero there.

A family of systems has \emph{same-size stability} if for
every $\eps>0$ some $\delta>0$ works in every positive
dimension for every system in the family. More precisely, a
normalized defect at most $\delta$ must imply the existence of
an exact model on the input space, changing each matrix by
normalized rank at most $\eps$. We treat a single system as a
family of one.

\begin{main}[Dimension criterion]\label{thm:D}
For a family of plane systems of bounded degree, allowing the
fields to vary, the following conditions are equivalent.
\begin{enumerate}
\item The family has same-size stability.
\item There is an integer $c\ge1$ such that for every nonempty
system in the family, every integer $n\ge c$ lies in $S(\PP)$.
\end{enumerate}
For a single nonempty system this is equivalent to the
greatest common divisor of the closed point degrees being one.
For an empty system there is a degree-uniform positive lower
bound on the normalized defect.
\end{main}

The integer $c$ in the theorem is a common upper bound for
the conductors of the dimension sets. It need not be the
smallest one. In the sufficiency direction we may take a
modulus depending only on $D,c,\eps$. Section~\ref{sec:arith}
also treats correction restricted to admissible sizes of a
single fixed system, where no gcd assumption is needed.

For example, over $\Q$ the locus
\[
 (x^2-2)(x^3-2)=0,\qquad y=0
\]
has closed points of degrees two and three and no point of
degree one. It has same-size stability. Using only the first
factor instead gives a locus whose positive model dimensions
are even. In odd dimensions a single bad column suffices to
produce unbounded sequences of near solutions with no exact
model of that size.

\subsection{Plan of the proof}

The proof of Theorem~\ref{thm:C} separates three situations
using only low-degree kernel tests. They concern the current
pair on the as yet unprocessed part of $V$.
\begin{enumerate}
\item A large common kernel of a polynomial in $A$ and a
polynomial in $B$ gives a finite-dimensional quotient algebra
after powers are chosen. Its dimension is bounded in terms of
the two degrees and the powers. Section~\ref{sec:point} finds
an exact submodule on most of the resulting space.
\item In the absence of a large kernel for any short nonzero
polynomial, Section~\ref{sec:free} packs rectangles and closes
them so as to invert $u$.
\item Otherwise one irreducible polynomial has a large kernel.
The two preceding tests, in the appropriate degree ranges,
put this case under the hypotheses of
Sections~\ref{sec:curve} and~\ref{sec:close}. The result is
a sum of models on finite quotients of thickened curves.
\end{enumerate}

Each separation that leaves a remainder must have a small
effect on the relations there. This is why the proof uses
projections approximately commuting with both operators.
The order in which the parameters are fixed is important.
First specify the tolerable defect \emph{after} a curve
separation. That fixes a bound on the necessary power of the
curve equation. The power bound specifies how small the
earlier simultaneous kernels must have become. Only then
do we fix the parameters for the preceding point separations.
Section~\ref{sec:scales} makes this reverse order explicit.

\section{Word identities and the cost of a change}\label{sec:rank}

We begin the finite argument. All dimensions, ranks and
codimensions in the proof are over the original field. We use
an ambient integer $n$ even on a space $V$ of dimension
$N\le n$. An estimate $r\le\beta n$ on a remainder always
refers to this original denominator. The remainder need never
be rescaled.

\subsection{Rank inequalities}

For linear maps $S,T$ between the same two spaces one has
\[
 \rk(S+T)\le\rk S+\rk T,\qquad
 |\rk S-\rk T|\le\rk(S-T).
\]
Composition on either side cannot increase rank. In particular,
given two lists of composable maps with the same source and
target at each position, telescoping gives
\begin{equation}\label{eq:tel}
 \rk(S_1\cdots S_l-T_1\cdots T_l)
 \le\sum_{j=1}^l\rk(S_j-T_j).
\end{equation}
The $j$th summand in the telescoping identity has middle factor
$S_j-T_j$, preceded by $T_1\cdots T_{j-1}$ and followed by
$S_{j+1}\cdots S_l$. This proves the estimate without any
invertibility assumption.

If a linear map $T$ has domain $V$ and $U\subset V$, then
\begin{equation}\label{eq:domain}
 \rk T\le\codim_V U+\rk(T|_U).
\end{equation}
More generally if $V$ is a sum of subspaces $U_i$ then
$\rk T\le\sum_i\rk(T|_{U_i})$. To see both inequalities,
write $T(V)$ as a sum of images of the chosen spaces, adding
a complement in the first case. If $H$ is a subspace of the
target and $\pi_H$ denotes the quotient map modulo $H$, then
\begin{equation}\label{eq:range}
 \rk(\pi_H T)=\rk T-\dim(\im T\cap H)\ge\rk T-\dim H.
\end{equation}
In the packing arguments $H$ will change after each choice of
a generator. The last inequality is uniform in that choice.

For square matrices acting on a common space we have
\begin{equation}\label{eq:null}
 \nul(ST)=\nul T+\dim(\ker S\cap\im T)
 \le\nul S+\nul T .
\end{equation}
Indeed the restriction of $T$ to $\ker(ST)$ maps onto the
intersection with kernel $\ker T$. Also $\nul(ST)$ is at least
each of $\nul S,\nul T$, by the product rank bound.

Suppose now that $A_0,B_0$ differ from $A,B$ by ranks at most
$e$. Define
\[
 C_D=4+(D+1)^3 .
\]
There are at most $(D+1)^2$ monomials of total degree at most
$D$. By \eqref{eq:tel} the change of each ordered monomial
has rank at most $De$. It follows that
\begin{align}
 \rk(f[A,B]-f[A_0,B_0])&\le D(D+1)^2 e,\label{eq:polychange}\\
 r_\PP(A_0,B_0)&\le r_\PP(A,B)+C_D e.\label{eq:defchange}
\end{align}
For the second inequality the commutator costs at most $4e$,
and the nullity of $u$ changes by at most the rank of the
change in its evaluation. If $A_0,B_0$ are block diagonal,
the defect on each block is at most the defect on the whole
space. For the unit test this uses the direct sum formula for
kernels.

\subsection{Exact reordering on one space}

There are exponentially many words of a given length in two
letters. To ensure all short word identities on a generator,
a quadratic number of kernel conditions suffices.

\begin{lem}[Common domain]\label{lem:words}
For an integer $t\ge2$ set
\[
 \W_t=\bigcap_{a+b\le t-2}\ker([A,B]A^a B^b)
 \quad(a,b\ge0).
\]
Then
\begin{equation}\label{eq:wordloss}
 \codim_V\W_t\le \binom t2\rk[A,B].
\end{equation}
For $v\in\W_t$ every word of length at most $t$ has the same
value on $v$ as the word with all copies of $A$ first and
all copies of $B$ last, with the multiplicities unchanged.
\end{lem}

\begin{proof}
The codimension bound follows by counting pairs $(a,b)$.
For reordering, argue by induction on the word length.
Words of length at most one are already ordered. When two
neighbors in a word are interchanged, the change on $v$ has
the form
\[
 \pm U[A,B]Wv
\]
for words $U,W$ with $W$ of length at most $t-2$, strictly
shorter than the current word. By induction $Wv=A^aB^b v$
with $a+b\le t-2$. The definition of $\W_t$ makes the
change zero. Successive neighbor interchanges reach the
ordered word.
\end{proof}

In particular, take two expressions in the operators which
agree as commutative polynomials, and suppose every expanded
word in both expressions has length at most $t$. Their
difference vanishes on $\W_t$. As a map on all of $V$ it has
rank at most $\binom t2\rk[A,B]$. This remains true
simultaneously for \emph{every} choice of scalar coefficients
of the given word lengths. We will change coefficients after
choosing the space $\W_t$.

The length bound refers to each expanded expression
\emph{before} commuting letters or cancelling terms. In
particular $p[A,B]^j$, for $\deg p\le d$, contributes length at
most $jd$. The vector to which a reordering is applied will
always be a chosen generator. No invariance of $\W_t$ under
$A$ or $B$ is assumed.

\begin{cor}[Multiple unit tests]\label{cor:units}
Let $u=u_1\cdots u_l$ with sum of total degrees at most $D$.
Then
\[
 \nul u[A,B]\le\sum_{a=1}^l \nul u_a[A,B]+
 \binom{\max\{D,2\}}2 \rk[A,B].
\]
\end{cor}
\begin{proof}
The ordered evaluation of the product and the product of
ordered evaluations agree on the common domain of
Lemma~\ref{lem:words}. Apply \eqref{eq:null} to the latter.
\end{proof}

To impose all the equations on a generator, choose from the
list a basis of its linear span inside the polynomials of total
degree at most $D$. This basis has size at most
\[
 b_D=(D+1)^2 .
\]
Taking the intersection of the corresponding kernels gives the
same space as taking all the kernels. If $r=r_\PP(A,B)$ then
\begin{equation}\label{eq:good}
 \begin{split}
 Z_t&=\W_t\cap\bigcap_i\ker h_i[A,B],\\
 \codim_V Z_t&\le\left(\binom t2+b_D\right)r .
 \end{split}
\end{equation}
The use of a basis here is solely a rank estimate. The equation
list remains unchanged at all later stages.

\subsection{How ranks are charged}

Suppose a direct decomposition $V=M\oplus R$ has been chosen.
A model already constructed on a subspace of $M$ is always
compared with the current operators as maps into $V$. To process
$R$, let $E$ be the projection onto $M$ along $R$ and put
\[
 A_R=(1-E)A|_R,\qquad B_R=(1-E)B|_R.
\]
If
\[
 \lambda=\max\{\rk[E,A],\rk[E,B]\},
\]
then
\begin{equation}\label{eq:compress}
 r_\PP(A_R,B_R)\le r_\PP(A,B)+C_D\lambda .
\end{equation}
Indeed, relative to this decomposition the operation
$T\mapsto [E,T]$ keeps the two off-diagonal blocks, changing the
sign of one of them. Its rank equals the rank of their sum as
off-diagonal operators. Deleting both therefore costs at most
$\lambda$ for each matrix. Apply \eqref{eq:defchange} and
restrict to the remainder block.

\begin{lem}[Addition of costs]\label{lem:sum}
Suppose an exact model on $M'\subset M$ has cost at most $l$
using $\codim_M M'$ and comparison with $(A,B)$ into $V$.
Suppose a second model on $R'\subset R$ has cost at most $l'$
for the compressed pair on $R$. The direct sum model on
$M'\oplus R'$ has cost at most $l+l'+\lambda$ for the pair on $V$.
\end{lem}

\begin{proof}
The two codimensions add. On $R'$ the discrepancy between each
original operator and its compression has rank at most
$\lambda$, since it is a restriction of an off-diagonal block.
Use the triangle inequality on $R'$ and then the sum of domain
ranks for $M'\oplus R'$. The maximum of the two resulting
sums is bounded by the sum of the two local maxima plus
$\lambda$.
\end{proof}

The correction on $M'$ does not change the input to the
construction on $R$. In particular a loss on $M'$ need not
enter \eqref{eq:compress}. The recursion will distinguish the
cost of an approximation on the part being removed from the
much smaller permitted error in the projection.

\section{Two polynomial tests and a linear selection lemma}\label{sec:elim}

The elementary facts in this section will convert small kernel
tests into independent arrays and then into finite model
algebras. The same elimination bound serves both purposes.

\subsection{Elimination with a degree bound}

For $s\ge1$ write
\[
 B(s)=4(s+1)^2 .
\]
Two polynomials below are called coprime if they have no common
nonconstant factor in $F[x,y]$. This condition permits them to
have common zeros.

\begin{lem}[Two univariate equations]\label{lem:elim}
Let $p,r$ be nonzero coprime polynomials of total degrees at most
$s$. There are nonzero $f\in F[x]$ and $g\in F[y]$ and
polynomials $a,b,c,e$ in $F[x,y]$ such that
\[
 f=ap+br,\qquad g=cp+er .
\]
The univariate degrees are at most $2s^2$. Each product on the
right has total degree at most $B(s)$, with even the sum of the
two factor degrees bounded by $B(s)$ for each nonzero product.
\end{lem}

\begin{proof}
For the first identity let $m=\deg_y p$ and $l=\deg_y r$.
If $m=l=0$, take $f=p$. Otherwise work over $F[x]$ with the
square coefficient matrix of
\[
 (a,b)\longmapsto ap+br,\qquad
 \deg_y a<l,\quad\deg_y b<m,
\]
in powers of $y$ below degree $m+l$. A space of polynomials of
degree less than zero means the zero space. Over $F(x)$ this
matrix is invertible. Indeed, $p,r$ are coprime in $F(x)[y]$
by the primitive polynomial lemma. Thus $ap=-br$ forces
$r\mid a$ and $p\mid b$ over $F(x)$, and the degree bounds
force $a=b=0$. The same implication holds when one polynomial
is constant in $y$.

For completeness, the primitive polynomial fact used here
follows by removing the gcd of the coefficients in $F[x]$.
A product of two polynomials with relatively prime coefficients
in each factor again has relatively prime coefficients. Otherwise
reducing modulo a common irreducible divisor of the product
coefficients would give two nonzero polynomials with zero
product over a field. Clearing denominators and removing these
contents therefore turns a common divisor of positive $y$-degree
over $F(x)$ into a common nonconstant factor over $F[x]$.

Take $f$ to be the determinant and apply the adjugate to
the coordinate vector of the constant polynomial $1$. This
gives the desired $a,b$. All matrix entries have $x$-degree at
most $s$. Thus the determinant has degree at most
$(m+l)s\le 2s^2$ and the coefficients of $a,b$ have degree
at most $(m+l-1)s$. Adding their possible $y$-degrees and
the total degree of $p$ or $r$ gives the asserted product
bound. Interchanging $x$ and $y$ gives the second identity.
\end{proof}

When $\deg_y p>0$ we will use the first identity also with
$r=u$. If $g_0(x)$ is coprime to $f(x)$, then $u$ is a unit
modulo $(g_0,p)$, since $f$ is a unit modulo $g_0$. In fact
$u$ is a unit modulo $(g_0,p^j)$ for every $j\ge1$. If
$zu=1+w$ with $w$ a multiple of $p$ in this latter quotient,
then $w^j=0$ and multiplication by
\[
 1-w+w^2-\cdots+(-w)^{j-1}
\]
gives an inverse. The argument is valid in every characteristic.

\subsection{A joint kernel condition}

Fix a tolerance $\tau>0$ and an integer $B_0$. We will say that
a pair on $V$ passes the \emph{joint kernel test} at
$(B_0,\tau)$, with denominator $n$, if for every nonzero
$f,g\in F[t]$ of degrees at most $B_0$ one has
\begin{equation}\label{eq:joint}
 \dim(\ker f(A)\cap\ker g(B))<\tau n .
\end{equation}
The condition is symmetric in the two variables. A failure
will be used in Section~\ref{sec:point} to remove a subspace of
dimension at least $\tau n$.

\begin{cor}\label{cor:intersection}
If \eqref{eq:joint} holds for $B_0\ge 2s^2$, then for any
coprime $p,r$ as in Lemma~\ref{lem:elim},
\begin{equation}\label{eq:coprime}
 \dim\bigl(\ker p[A,B]\cap\ker r[A,B]\bigr)
 <\tau n+\binom{B(s)}2\rk[A,B].
\end{equation}
\end{cor}
\begin{proof}
Intersect the displayed common kernel with $\W_{B(s)}$.
The identities of Lemma~\ref{lem:elim} act on every vector of
the resulting space, by Lemma~\ref{lem:words}. The two
univariate evaluations thus kill this space. Apply
\eqref{eq:joint} and \eqref{eq:wordloss}.
\end{proof}

This estimate holds uniformly over all coefficients of $r$.
Later we apply it to many different linear combinations on
the same space. We do not intersect the separate kernels or
add the separate errors.

\subsection{Avoiding a polynomial}

\begin{lem}\label{lem:avoid}
For a nonzero $q\in F[x]$ and any integer $L>\deg q$ there is
a monic polynomial $g$ of degree $L$ coprime to $xq$.
\end{lem}
\begin{proof}
Take
\[
 g(x)=1+x^{L-\deg q}\frac{q(x)}{\lc(q)} .
\]
Its constant term is one, and its residue modulo any nonconstant
factor of $q$ is one.
\end{proof}

The construction avoids an issue that would arise from
specializing $x$ to many different field elements. In a small
finite field every linear polynomial $x-a$ might already
divide $q$. The degree $L$ is fixed in advance, and the
quotient $F[x]/(g)$ need be neither a field nor reduced.

\subsection{Simultaneous independence at one vector}

We use the finite-dimensional consequence of Meshulam and
\v{S}emrl \cite[Corollary 2.3]{MS} stated below. We include
the proof in order to keep track of the rank threshold over
small fields.

\begin{lem}[Linear selection]\label{lem:select}
Let $T_1,\ldots,T_m\colon U\to Z$ be linear maps between
finite-dimensional spaces over any field, with $m\ge1$.
If every combination with a nonzero coefficient vector has
rank at least $m$, there is a vector $v\in U$ for which
$T_1v,\ldots,T_mv$ are linearly independent.
\end{lem}

\begin{proof}
If $|F|=q<\infty$, the kernels of the combinations are
indexed by at most $(q^m-1)/(q-1)$ projective classes of
nonzero coefficient vectors. Each kernel contains at most a
fraction $q^{-m}$ of $U$. Thus their union has relative size
at most
\[
 \frac{1-q^{-m}}{q-1}<1 .
\]
Any vector outside the union works.

Over an infinite field choose $v$ for which the dimension $k$
of the span of the images is largest. If $k<m$, number the
maps so that the first $k$ images are independent and take
a nontrivial combination $T$ with $Tv=0$. For any $w\in U$
the polynomial in $t$ with values in $\bigwedge^{k+1}Z$ given by
\[
 T_1(v+tw)\wedge\cdots\wedge T_k(v+tw)\wedge T(v+tw)
\]
vanishes for every $t\in F$, by maximality. Each coefficient
vanishes. Since $Tv=0$, the linear coefficient is
\[
 T_1v\wedge\cdots\wedge T_kv\wedge Tw.
\]
It follows that $Tw$ lies in a fixed space of dimension $k$ for
all $w$. The case $k=0$ gives $Tw=0$ directly. In all cases
$\rk T\le k<m$, a contradiction.
\end{proof}

\begin{cor}[Packing modulo a chosen space]\label{cor:pack}
Suppose $T_1,\ldots,T_m\colon U\to C$ satisfy
\[
 \rk\Bigl(\sum_i c_i T_i\Bigr)\ge\dim C-l
 \qquad(c\ne0).
\]
Starting with any subspace $H\subset C$, one may add lists
$(T_1v,\ldots,T_mv)$ independent modulo the space already
spanned, ending with a space $H'$ such that
\[
 \dim C-\dim H'<l+m .
\]
\end{cor}
\begin{proof}
As long as the current codimension is at least $l+m$, the
rank bound after projection modulo the current space is at
least $m$ by \eqref{eq:range}. Apply Lemma~\ref{lem:select}.
Each step increases the dimension by exactly $m$.
\end{proof}

Here and below a rank loss $l$ may be a real upper bound.
No part of this argument requires a new common domain after
a vector has been chosen. The same maps on the same domain
are used at every step. This is what keeps the bound independent
of the number of lists.

\section{Projections onto kernels of powers}\label{sec:proj}

We next prepare to split off a large kernel. A large kernel
by itself does not give a useful direct summand. Even for a
single operator the kernel can be contained in the image.
The relevant quantity is the dimension gained by doubling
the exponent.

\subsection{A one-operator estimate}

Let $P$ act on $V$ and put $d_j=\dim\ker P^j$. The map $P^j$
takes $\ker P^{2j}$ onto $\ker P^j\cap\im P^j$ with kernel
$\ker P^j$. Thus
\begin{equation}\label{eq:overlap}
 \dim(\ker P^j\cap\im P^j)=d_{2j}-d_j .
\end{equation}
For $0<\alpha\le1$ let
\[
 J(\alpha)=2^{\ceil{1/\alpha}} .
\]
There is a power of two $j\le J(\alpha)$ with
$d_{2j}-d_j\le\alpha n$. To see this, sum the successive
differences beginning at $j=1$ and ending at
$j=J(\alpha)/2$. Their sum is at most $\dim V\le n$.

\begin{lem}[Approximate splitting]\label{lem:split}
For an endomorphism $Q$ of $V$ put $U=\ker Q$ and
$s=\dim(U\cap\im Q)$. There is a projection $E$ onto $U$
such that every endomorphism $T$ of $V$ satisfies
\begin{equation}\label{eq:proj}
 \rk[E,T]\le 2\rk[Q,T]+2s .
\end{equation}
The same projection works for every $T$.
\end{lem}

\begin{proof}
Take $R_0$ a complement of $U\cap\im Q$ in $\im Q$.
Then $U\cap R_0=0$ and
\[
 \dim U+\dim R_0=\dim V-s.
\]
Choose an $s$-dimensional $R_1$ completing $U\oplus R_0$ to $V$
and take $E$ along $R_0\oplus R_1$.

On $U$ the rank of $(1-E)T$ equals that of $QT$, since
$Q$ kills $U$ and is injective on $\ker E$. This rank is at
most $\rk[Q,T]$. For the opposite direction,
\[
 \rk(ET|_{\ker E})\le \rk(ET|_{R_0})+s.
\]
For $v\in R_0$ write $v=Qw$ with $w$ chosen linearly in $v$.
Then $ETv=EQT w+E[T,Q]w$. The first term lies in
$E(\im Q)$, of dimension $s$. Hence the rank in this direction is at most
$\rk[Q,T]+2s$. The two off-diagonal ranks add to
$\rk[E,T]$, proving \eqref{eq:proj}.
\end{proof}

Two distinct contributions of $s$ occur. One accounts for
the part of the complement outside $\im Q$. The other accounts
for images in $\im Q$ that project back to $U$.

\begin{cor}\label{cor:power}
If $\deg p\le d$, $d\ge1$, and $P=p[A,B]$, one can take
$1\le j\le J(\alpha)$ and a projection $E$ onto $\ker P^j$
for which, for $T=A,B$,
\[
 \rk[E,T]\le 2\alpha n+
 2\binom{dJ(\alpha)+1}2\rk[A,B].
\]
\end{cor}
\begin{proof}
Choose $j$ by \eqref{eq:overlap} and apply
Lemma~\ref{lem:split} to $Q=P^j$. The commutator $[Q,T]$
vanishes on $\W_{dJ(\alpha)+1}$.
\end{proof}

\subsection{Simultaneous kernels}

Point separations require a projection onto an actual
intersection. Multiplying two projections need not give a
projection. It suffices to know that the product has little
image outside the desired intersection.

\begin{lem}[Intersection]\label{lem:intersection}
Let $U=\ker Q$ and $W=\ker S$ and let $E_1,E_2$ be
projections onto $U,W$ respectively. There is a projection $E$
onto $U\cap W$ with
\begin{align}
 \rk(E-E_1E_2)&\le \rk[S,E_1],\label{eq:prod}\\
 \rk[E,T]&\le \rk[E_1,T]+\rk[E_2,T]+2\rk[S,E_1]
 \label{eq:twoproj}
\end{align}
for every $T$.
\end{lem}

\begin{proof}
The map $E_1E_2$ has image in $U$ and fixes $U\cap W$.
The dimension of its image modulo $U\cap W$ is exactly
$\rk(SE_1E_2)$. Since $SE_2=0$ this is at most $\rk[S,E_1]$.
Take any retraction $R\colon U\to U\cap W$ and set
$E=RE_1E_2$, including the image back into $V$. Then $E$
is a projection and \eqref{eq:prod} follows from the quotient
dimension just computed. Expand $[E_1E_2,T]$ by the product
rule and bound $[E-E_1E_2,T]$ by twice the rank of the
difference.
\end{proof}

\begin{prop}[Simultaneous powers]\label{prop:joint}
Let $f,g\in F[t]$ be nonzero of degrees at most $B_0\ge1$.
For $0<\alpha\le1$ there are powers $j,k\le J(\alpha)$
and a projection $E$ onto
\[
 M=\ker f(A)^j\cap\ker g(B)^k
\]
such that, for $T=A,B$,
\begin{equation}\label{eq:sim}
 \rk[E,T]\le 8\left(\alpha n+
 \binom{2B_0J(\alpha)+2}2\rk[A,B]\right).
\end{equation}
In particular $\dim M\ge\dim(\ker f(A)\cap\ker g(B))$.
\end{prop}

\begin{proof}
Choose the powers separately by \eqref{eq:overlap}. Write
$Q=f(A)^j$ and $S=g(B)^k$. Put $z$ equal to the binomial
coefficient times the commutator rank in \eqref{eq:sim}.
The commutators of either $Q$ or $S$ with $T$, and $[Q,S]$,
all have rank at most $z$ by Lemma~\ref{lem:words}. Take
the projections given by Lemma~\ref{lem:split} for $Q$ and $S$.
Its simultaneous assertion, applied also with $S$ in the role
of $T$ for the first projection, gives
\[
 \rk[E_i,T]\le 2z+2\alpha n,\qquad
 \rk[S,E_1]\le 2z+2\alpha n .
\]
Apply \eqref{eq:twoproj}. The dimension assertion follows by
inclusion of the first kernels into the respective higher
kernels.
\end{proof}

The proof never assumes that $f(A)$ and $g(B)$ preserve each
other's kernels exactly. The retraction at the end is an
ordinary map onto the actual intersection in $V$. This permits
an exact polynomial calculation on that space.

\section{Two univariate equations}\label{sec:point}

Let $f,g$ be nonconstant univariate polynomials of degrees
$a,b$, respectively. After scaling assume they are monic. Set
\[
 M=\ker f(A)\cap\ker g(B),\qquad
 \mathcal B=F[x,y]/(f(x),g(y)).
\]
The monomials $x^iy^j$ with $i<a$ and $j<b$ form a basis
of $\mathcal B$ by successive monic division. In particular
$\dim_F\mathcal B=ab$, with no requirement on roots or
multiplicities.

\begin{prop}[An invariant part of a common kernel]\label{prop:point}
Let $t\ge 2(a+b)+D+2$. There is a subspace $M'\subset M$,
invariant for $A,B$, on which the original restrictions are
an exact model of $\PP$ and
\begin{equation}\label{eq:pointloss}
 \dim M-\dim M'\le
 \left(\binom t2+b_D+ab\right) r_\PP(A,B).
\end{equation}
\end{prop}

\begin{proof}
Take $Z=M\cap Z_t$ with $Z_t$ as in \eqref{eq:good}. Let $M_0$
be the span of
\[
 A^i B^j v,\qquad v\in Z,\quad 0\le i<a,\quad 0\le j<b .
\]
We first prove
\[
 Z\subset M_0\subset M,\qquad AM_0+BM_0\subset M_0 .
\]
The first inclusion uses the constant monomial. To see that
$f(A)$ kills the displayed vectors, commute it through the
monomial on $v$, bringing $f(A)$ to the right where it kills
$v$. The analogous argument applies to $g(B)$. All expanded
lengths are at most $a+b-2+\max(a,b)\le t$.
This proves the second inclusion.

Multiplication on the left by $A$ or $B$ raises the appropriate
exponent after reordering. If the first exponent reaches $a$,
use the equality $f(A)v=0$ and commute past the powers of $B$
on $v$ to express the result as a linear combination of the
displayed vectors. For the second exponent use $g(B)v=0$.
The degree of a monic reduction does not increase. This
argument proves invariance even if the displayed family has
linear relations.

The same reordering shows that the commutator and every
$h_i[A,B]$ annihilate $M_0$. The word lengths used for this
are bounded by $a+b-2+\max(2,D)$. Thus the restrictions give
a representation of $\mathcal B$ satisfying the equations.
It remains to impose the unit condition without discarding
too many dimensions.

Let $U=u[A,B]|_{M_0}$. The powers of the class of $u$ in the
$ab$-dimensional algebra obey a monic relation of degree at
most $ab$. Passing to the action on $M_0$ gives a relation
\[
 U^l w(U)=0,\qquad 0\le l\le ab,\qquad w(0)\ne0 .
\]
Since $w(t)=w(0)+t w_1(t)$, the endomorphism $U$ is
surjective on $\im U^l$. It commutes on $M_0$ with both
restrictions. Hence $M'=\im U^l$ is invariant and gives the
desired model. By \eqref{eq:null},
\[
 \dim M_0-\dim M'\le ab\,\nul U
 \le ab\,\nul u[A,B].
\]
Together with \eqref{eq:good} and $Z\subset M_0$ this gives
\eqref{eq:pointloss}.
\end{proof}

\subsection{Why the bounded algebra matters}

There is no bound on the dimension of the generalized zero
space of an arbitrary endomorphism in terms of its nullity
alone. A single nilpotent Jordan block has nullity one. The
bounded degree of a relation on $U$ is essential to the final
step above. The proof retains the full multiplicity and
extension data of the representation on $M'$. No decomposition
of a module over $\mathcal B$ into cyclic direct summands has
been used.

\begin{cor}[A point separation]\label{cor:point}
If \eqref{eq:joint} fails at $(B_0,\tau)$, take
$0<\alpha\le1$, $J=J(\alpha)$ and
\[
 t=4B_0J+D+2.
\]
There is a projection $E$ with $\dim\im E\ge\tau n$ satisfying
\eqref{eq:sim}. On a subspace of $\im E$ the original
restrictions form an exact model with local cost at most
\[
 \left(\binom t2+b_D+(B_0J)^2\right)r_\PP(A,B).
\]
\end{cor}
\begin{proof}
Choose witnessing $f,g$. Neither is constant because
$\tau n>0$. Apply Proposition~\ref{prop:joint} and then
Proposition~\ref{prop:point} with $f^j,g^k$ in place of $f,g$.
The latter degrees are at most $B_0J$. The local cost is just
the omitted dimension.
\end{proof}

We use the term \emph{point} because the two univariate
equations give a finite algebra. The zeros can include several
closed points at once. The ability to remove all of them in
one operation is useful when the field has small cardinality or
the equations are inseparable.

\subsection{A direct bound for fixed annihilators}

If $\PP$ includes monic equations $f(x),g(y)$ of degrees
$a,b$, then $\codim M\le2r_\PP(A,B)$. In this case the
preceding proof already gives a linear bound without any
separations. Indeed, putting $t=2(a+b)+D+2$ gives
\[
 \mathcal E_V(M',A|_{M'},B|_{M'})
 \le\left(2+\binom t2+b_D+ab\right)r_\PP(A,B).
\]
If a rational admissible point exists, the same linear bound
applies to both changes in the original dimension.

The estimate also covers fixed nonreduced point schemes. For
example, suppose the equations are $x^a=y^b=0$ and we impose
the invertibility of $1+xy$. In an exact model this unit
condition is automatic. If it is omitted from the input defect,
the same conclusion follows by omitting it from the proof
and observing that $XY$ is nilpotent on the corrected model.

\section{Rectangles without a short relation}\label{sec:free}

Suppose that the current space $V$ has dimension $N\le n$.
We first describe the case in which all nonzero polynomials
of bounded degree have small kernels. The desired change can
then be made on the boundary of a rectangle. If this approach
fails, an irreducible polynomial has a large kernel, which
will be treated separately.

\subsection{A finite rectangle on which a polynomial is a unit}

\begin{lem}\label{lem:rectunit}
Let $u\in F[x,y]$ be nonzero of total degree at most $D$, and
take integers
\[
 a>D,\qquad b>aD.
\]
There are monic polynomials $g(x),h(y)$ of degrees $a,b$
respectively such that $x,y,u$ are units in
\[
 \mathcal R=F[x,y]/(g(x),h(y)).
\]
\end{lem}

\begin{proof}
Write $u=\sum_{i=0}^d u_i(x)y^i$ with $u_d\ne0$. Apply
Lemma~\ref{lem:avoid} to $u_d$ to choose $g$. In
$R=F[x]/(g)$ both $x$ and $u_d$ are units. Relative to the
basis $1,x,\ldots,x^{a-1}$ let $U_i$ be the matrix of
multiplication by $u_i$ on $R$. The determinant
\[
 w(y)=\det\left(\sum_{i=0}^d U_i y^i\right)
\]
has leading coefficient $\det U_d\ne0$ in degree $ad$. If
$d=0$ it is a nonzero constant. Use Lemma~\ref{lem:avoid} on
$w$ to choose $h$ coprime to $yw$. Over $F[y]/(h)$ the
multiplication matrix for $u$ is invertible by the adjugate
identity. In particular multiplication by $u$ has $1$ in
its image, as required.
\end{proof}

For $u=1$ we can use $g=x^a-1$ and $h=y^b-1$ with any
positive $a,b$. This variant uses cyclic shifts on the
rectangle. It will be useful for estimating rates on inputs
which already pass the relevant kernel tests.

\subsection{Packing and closing rectangles}

\begin{prop}\label{prop:free}
Suppose that the $h_i$ are zero polynomials, that $u\ne0$
and that an algebra $\mathcal R$ of the preceding form with
$u$ a unit has been chosen. Let
\[
 \nu=\max_{0\ne f\in\Span_F\{x^i y^j:0\le i<a,\ 0\le j<b\}}
 \nul f[A,B].
\]
An exact model can be placed on a subspace of $V$ with cost
at most
\begin{equation}\label{eq:freecost}
 \nu+\binom{a+b}2\rk[A,B]+ab+
 \frac{N}{\min(a,b)} .
\end{equation}
\end{prop}

\begin{proof}
Use $\W_{a+b}$ as the space of possible generators. On this
space consider the $ab$ maps
\[
 v\longmapsto A^i B^jv \qquad (0\le i<a,\ 0\le j<b).
\]
Every nontrivial linear combination has rank at least
\[
 N-\nu-\binom{a+b}2\rk[A,B].
\]
This follows by first estimating its rank on $V$, then
using \eqref{eq:domain} and Lemma~\ref{lem:words}. Apply
Corollary~\ref{cor:pack} with $C=V$ and $H=0$. The
codimension left after packing is less than the first three
terms of \eqref{eq:freecost}.

For each generator $v$ selected, identify the basis of the
corresponding copy of $\mathcal R$ with its array by sending
$x^iy^j$ to $A^iB^jv$. The monic divisors in distinct variables
guarantee that these monomials form a basis. Multiplication by
$x$ agrees with $A$ when $i<a-1$. Multiplication by $y$ agrees
with $B$ when $j<b-1$, by reordering on $v$. These are equalities
of vectors in $V$, with no projection to the copy of the
algebra. Thus the two changes on the array have ranks at
most $b$ and $a$. Summing over the disjoint arrays proves
the last term.
\end{proof}

\begin{figure}[htb]
\centering
\begin{tikzpicture}[scale=.69,every node/.style={font=\small}]
\fill[sea!9] (-.42,-.42) rectangle (5.42,3.42);
\fill[rust!17] (5.58,-.42) rectangle (6.42,4.42);
\fill[ink!14] (-.42,3.58) rectangle (5.42,4.42);
\foreach \i in {0,...,6} {
\foreach \j in {0,...,4} {\fill[ink] (\i,\j) circle(2.3pt);}}
\draw[sea,very thick,->] (1.08,1)--(1.89,1);
\draw[sea,very thick,->] (1,1.08)--(1,1.89);
\node[below] at (1.5,.95) {$A$};
\node[left] at (.95,1.5) {$B$};
\node[below] at (0,-.44) {$v$};
\node[above] at (3,4.5) {$j=b-1$};
\node[right] at (6.6,2) {$i=a-1$};
\end{tikzpicture}
\caption{A rectangle with $a=7,b=5$. Only the last column
is charged for the first operator and only the last row for
the second, including their common corner. The closure can
use a general pair of monic polynomials.}
\label{fig:rectangle}
\end{figure}

\subsection{The alternative produces an irreducible equation}

Take $H\ge\max\{a+b,D,2\}$ and let $\theta>0$. Suppose
$N>3\theta n$ and $r=r_\PP(A,B)\le\theta n$. Consider the
condition
\begin{equation}\label{eq:short}
 \nul f[A,B]<\theta n
 \quad\text{for all nonzero }f\text{ with }\deg f\le H .
\end{equation}
If it holds, every $h_i$ must be the zero polynomial. Indeed
the nullity of any $h_i[A,B]$ is at least $N-r>\theta n$.
Also $u\ne0$ because $\nul u[A,B]\le r<N$. Thus when
$a>D$ and $b>aD$ the preceding construction applies.

\begin{lem}\label{lem:factor}
Suppose \eqref{eq:short} fails and
\[
 \left(1+\binom H2\right) r<\frac{\theta}{2H}n .
\]
There is an irreducible $p\in F[x,y]$ of total degree at most
$H$ such that
\begin{equation}\label{eq:p}
 \nul p[A,B]\ge\frac{\theta}{2H}n,\qquad p\nmid u .
\end{equation}
\end{lem}

\begin{proof}
Take a witnessing $f$, necessarily nonconstant, and write
it up to a nonzero scalar as a product of at most $H$
irreducibles counted with multiplicity. Its ordered evaluation
agrees on $\W_H$ with the corresponding product. By
\eqref{eq:null} the sum of the factor nullities is at least
$\theta n-\binom H2r\ge\theta n/2$. This proves the first
inequality for some factor $p$.

If $u=wp$, then $u[A,B]$ and $w[A,B]p[A,B]$ agree on
$\W_H$ because $\deg u\le D\le H$ when $u\ne0$.
For $u=0$ take $w=0$. Thus
\[
 \nul p[A,B]\le \nul u[A,B]+\binom H2 r,
\]
contradicting the hypothesis.
\end{proof}

This is the only factorization used to choose the curve. We
can take any witnessing irreducible over the given field.
A polynomial splitting after field extension creates no extra
case.

\section{Packing chains on a curve}\label{sec:curve}

We work on one current space $V$ of dimension $N\le n$.
Let $H\ge\max(D,2)$, let $p$ be a nonconstant irreducible
polynomial of degree at most $H$ with $p\nmid u$, and set
\[
 P=p[A,B],\qquad r=r_{\PP}(A,B).
\]
For the curve argument choose the order of the two coordinates
so that $d=\deg_y p>0$. Thus $x$ may denote the second original
coordinate. To avoid any change in defects, write $X,Y$ for
the operators in the chosen order and continue to evaluate
$p[A,B]$, the $h_i[A,B]$, and $u[A,B]$ in the \emph{original}
order, interpreting each polynomial in the original variables
for this evaluation. Every subsequent use of \eqref{eq:coprime}
also refers to the original order. A word in $X,Y$ on a
generator in $\W_t$ can be reordered either way by
Lemma~\ref{lem:words}.

\subsection{Parameters and spaces}

Choose integers $J,L\ge1$. The integer $J$ bounds the lengths
of the chains. The integer $L$ is the number of columns in
each array. Put
\begin{equation}\label{eq:st}
 s_0=L+H+D,\qquad t=B(s_0)+2JH+2s_0+2 .
\end{equation}
Assume the pair passes the joint kernel test \eqref{eq:joint}
at $(B(s_0),\tau)$. In this section write
\[
 z=\left(\binom t2+b_D\right)r,\qquad
 l=\tau n+2z .
\]
Use $Z_t$ from \eqref{eq:good} as the domain condition for
each generator, so $\codim Z_t\le z$.

Define
\[
 M_0=0,\qquad M_j=\ker P^j,\qquad C_j=P^{j-1}M_j
 \quad(1\le j\le J).
\]
Then
\begin{equation}\label{eq:bottom}
 C_j\subset\ker P,\quad C_{j+1}\subset C_j,\quad
 \dim C_j=\dim M_j-\dim M_{j-1}.
\end{equation}
For nesting use $P M_{j+1}\subset M_j$. For the dimension
formula the kernel of $P^{j-1}|_{M_j}$ is $M_{j-1}$. In
particular,
\begin{equation}\label{eq:sumC}
 \sum_{j=1}^J\dim C_j=\dim M_J.
\end{equation}
We shall use the subspaces
\[
 C_j^*=P^{j-1}(Z_t\cap M_j)\subset C_j.
\]
Their codimensions in $C_j$ are at most $z$. This follows
by applying \eqref{eq:domain} to $P^{j-1}|_{M_j}$.

\subsection{Which chain lengths respect the equations?}

For an exact model on a quotient by $p^j$, it suffices that
$p^j$ divide every $h_i$. We call such a height $j$ admissible.
The admissible heights in $[1,J]$ form an initial interval,
possibly empty. A zero polynomial satisfies every divisibility
test. A height excluded by one equation has small bottom space.

\begin{lem}\label{lem:forbidden}
If $1\le j\le J$ is inadmissible, then $\dim C_j\le l$.
\end{lem}

\begin{proof}
Choose a nonzero $h_i=p^e q$ with $0\le e<j$ and $p\nmid q$.
For each $v\in Z_t\cap M_j$,
\[
 q[A,B]P^{j-1}v=P^{j-1-e}h_i[A,B]v=0 .
\]
The identity follows by reordering on $v$, with both word
length bounds at most $D+JH$. Hence
\[
 C_j^*\subset\ker P\cap\ker q[A,B].
\]
Since $p,q$ are coprime and both degrees are at most $s_0$,
Corollary~\ref{cor:intersection} shows that the right side
has dimension at most $\tau n+z$. Add the loss from $C_j$
to $C_j^*$.
\end{proof}

Thus we may skip the inadmissible heights in the packing.
In particular we do not pass from an equation $p^e=0$ to its
radical. An exponent $e>1$ can contribute $e$ different
levels to a single array.

\subsection{The maps at one height}

For an admissible $j$ consider the $Ld$ maps defined on
$Z_t\cap M_j$ by
\begin{equation}\label{eq:maps}
 T_{ab}v=X^aY^bP^{j-1}v,\qquad 0\le a<L,\quad 0\le b<d .
\end{equation}
Their images lie in $C_j$. To check this at the level of
vectors, use
\[
 X^aY^b P^{j-1}v=P^{j-1} X^aY^b v,\qquad
 P^j X^aY^b v=X^aY^b P^jv=0.
\]
Both identities follow from the common domain, since
$a+b+jH\le L+H+JH\le t$.

\begin{lem}\label{lem:maps}
Every nontrivial combination of the maps \eqref{eq:maps}
has rank at least $\dim C_j-l$.
\end{lem}

\begin{proof}
A combination is given by a polynomial
\[
 q(x,y)=\sum_{a,b}q_{ab}x^ay^b\ne0.
\]
Its degree in $y$ is less than $d$ and its total degree is at
most $s_0$. Since $p$ is irreducible with $\deg_y p=d$, it
is coprime to $q$. The corresponding combination in
\eqref{eq:maps} has image $q[A,B]C_j^*$, with equality
by reordering on the generators. The dimension of the
kernel of $q[A,B]$ on $C_j^*$ is at most $\tau n+z$ by
Corollary~\ref{cor:intersection}, since $C_j^*\subset\ker P$.
As $\dim C_j^*\ge\dim C_j-z$, the claim follows.
\end{proof}

\subsection{Packing all bottom spaces}

Proceed from $j=J$ down to $1$, maintaining the span of
\emph{all} bottom vectors selected so far. Put $H_{J+1}=0$.
At stage $j$ the space $H_{j+1}$ already selected lies in
$C_j$, by nesting. If $j$ is inadmissible leave this space
unchanged. Otherwise apply Corollary~\ref{cor:pack} to
\eqref{eq:maps} with $C=C_j$ and initial space $H_{j+1}$.
Write $H_j$ for the space at the end of this step.
Lemmas~\ref{lem:forbidden} and~\ref{lem:maps} give
\begin{equation}\label{eq:defH}
 H_{j+1}\subset H_j\subset C_j,\qquad
 \dim C_j-\dim H_j\le l+Ld .
\end{equation}
The family of all selected bottom vectors is independent.

The use of the preceding space in this argument is necessary.
For example, take a nilpotent operator on a two-dimensional
space with basis $v,w$ and $Pv=w$, $Pw=0$. The singleton
$Pv$ is an independent family in $C_2$ and the singleton $w$
is an independent family in $C_1$. Lifting both gives the list
$v,w,w$. Independence at each stage separately gives no
independence of the lifts.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[scale=.84,every node/.style={font=\small}]
\foreach \x/\h in {0/4,1/4,2/3,3/2,4/2,5/1}{
  \foreach \y in {1,...,\h}{
    \filldraw[fill=sea!10,draw=sea] (\x,\y) rectangle ++(.83,.77);
  }
  \fill[ink!20] (\x+.04,1.04) rectangle ++(.75,.69);
  \ifnum\h>1 \foreach \y in {2,...,\h}{\draw[ink,thick,->] (\x+.415,\y+.2)--++(0,-.58);}\fi
}
\foreach \xx/\h in {1.83/4,2.83/3,4.83/2,5.83/1}{
 \draw[rust,thick] (0,{\h+.83}) -- (\xx,{\h+.83});
 \node[left] at (-.08,{\h+.38}) {$H_{\h}$};
}
\node[below] at (2.9,.94) {jointly independent bottom arrays};
\end{tikzpicture}
\caption{A square represents $Ld$ vectors. Applying $P$
moves down a column. The number of squares in row $j$,
counting from the bottom, is $\dim H_j/(Ld)$.}
\label{fig:chain}
\end{figure}

\subsection{Lifting from the bottom}

For a generator $v$ chosen at height $j$, take the entire list
\begin{equation}\label{eq:lift}
 X^aY^b P^e v,\qquad
 0\le a<L,\quad 0\le b<d,\quad 0\le e<j.
\end{equation}
The remaining height of an entry is $j-e$.

\begin{prop}[Joint lifting]\label{prop:lift}
All entries of \eqref{eq:lift} for all the chosen generators
are independent in $M_J$. Their span $M'$ satisfies
\begin{equation}\label{eq:liftloss}
 \dim M_J-\dim M'\le J(l+Ld).
\end{equation}
\end{prop}

\begin{proof}
Applying $P^J$ to an entry gives zero. Indeed after moving
the factors to the right the power on $v$ is $J+e\ge j$.
The expanded lengths here are bounded by $2JH+L+H$.

If there were a dependence, let $m$ be the greatest remaining
height among the terms with nonzero coefficient. Apply
$P^{m-1}$ to the relation. All terms of smaller remaining
height vanish, and a surviving term becomes
$X^aY^b P^{j-1}v$. Reordering is valid with the same length
bound. Among the terms at height $m$, the index of this
bottom vector determines the original term, since the
generator determines $j$ and $e=j-m$. We obtain a nonzero
dependence of the selected bottom vectors. This is impossible.

Let $N_j$ denote the number of generators chosen at stage
$j$. By the construction,
\[
 \dim H_i=Ld\sum_{j=i}^J N_j,\qquad
 \dim M'=Ld\sum_{j=1}^J jN_j=\sum_{i=1}^J\dim H_i .
\]
Subtract from \eqref{eq:sumC} and use \eqref{eq:defH}.
\end{proof}

Equation \eqref{eq:liftloss} charges each bottom deficit once
at the corresponding level. The codimension of the domain of
possible generators is independent of the number of arrays.
Both facts are needed when $n$ tends to infinity with the
length and width parameters fixed.

\section{Finite quotients of a thickened curve}\label{sec:close}

Keep the notation of Section~\ref{sec:curve}. We now put
two commuting maps on each array in \eqref{eq:lift}. Three
features will be needed. The quotient must have exactly the
desired basis, the element $u$ must be a unit, and multiplication
must agree with the old operators on a subspace of small
codimension. Only the third feature involves the original
matrices.

\subsection{The quotient and its basis}

Write
\[
 p(x,y)=\sum_{b=0}^d p_b(x)y^b,\qquad h=p_d,\qquad
 e_p=\max_{p_b\ne0}\deg p_b\le H .
\]
Suppose $L>2H^2+H$. Since $p$ is irreducible and $p\nmid u$,
Lemma~\ref{lem:elim} gives $a_0,b_0\in F[x,y]$ and a nonzero
$f\in F[x]$ with
\[
 f=a_0p+b_0u,\qquad \deg f\le 2H^2.
\]
Apply Lemma~\ref{lem:avoid} to $hf$ to obtain a monic $g$ of
degree $L$ coprime to $xhf$. In the coefficient ring
$R=F[x]/(g)$ all three of $x,h,f$ are units. For $1\le j\le J$
put
\[
 \mathcal B_j=F[x,y]/(g,p^j)=R[y]/(p^j).
\]
The class of $u$ is a unit by the argument after
Lemma~\ref{lem:elim}. If $j$ is admissible then all $h_i$
vanish in $\mathcal B_j$.

\begin{lem}\label{lem:basis}
The classes
\[
 x^ay^b p^e,\qquad
 0\le a<L,\quad 0\le b<d,\quad 0\le e<j
\]
form an $F$-basis of $\mathcal B_j$.
\end{lem}

\begin{proof}
The leading coefficient of $p^j$ in $y$ is $h^j$, a unit
in $R$. Division by $p^j$ thus gives a free $R$-module with
basis $1,y,\ldots,y^{dj-1}$. To see uniqueness over this
possibly nonreduced ring, the leading term of a nonzero
multiple of $p^j$ has degree at least $dj$, since multiplication
by $h^j$ cannot kill a nonzero coefficient.

The polynomial $y^bp^e$ has degree $b+de$ and leading
coefficient $h^e$ in $y$. Its degree runs once through the
integers from $0$ to $dj-1$. In this order the change of
basis is triangular with units on the diagonal. This proves
the assertion over $R$, and using the powers of $x$ below
degree $L$ gives the stated $F$-basis.
\end{proof}

For every selected generator of height $j$ let
$\Phi_v$ send this basis to the array \eqref{eq:lift}. It is
a linear isomorphism onto the array span. Transport the
multiplication operators by $x,y$ through $\Phi_v$. Denote the
result by $X',Y'$ on that array span. They are an exact model
in the chosen order of variables. The inverse coordinate
permutation gives a model in the original order.

\subsection{Agreement at the last row}

\begin{lem}\label{lem:boundary}
On the array of height $j$ the two changes, as maps into
$V$, have ranks at most $dj$ and $e_p j$, respectively.
\end{lem}

\begin{proof}
For the first operator there is agreement on all basis
vectors with $a<L-1$. This leaves just $dj$ vectors. For
the second there is agreement on all basis vectors with
$b<d-1$ by the word identities. At the last row use the
following vectors for comparison:
\begin{equation}\label{eq:lasth}
 \Phi_v(h x^a y^{d-1}p^e),\qquad
 0\le a<L-e_p,\quad 0\le e<j .
\end{equation}
The corresponding elements of $\mathcal B_j$ are independent
in the last row, since multiplication by $h$ is a unit on
each copy of $R$. Their span is independent of all the earlier
rows.

The identity to be used in the quotient is
\begin{equation}\label{eq:lastid}
 y\cdot h x^a y^{d-1}p^e
 =x^a p^{e+1}-\sum_{b<d}p_b(x)x^a y^b p^e .
\end{equation}
On the left before multiplication by $y$, and on the right
after this substitution, the coefficients of the $y^bp^e$
basis terms have $x$-degrees less than $L$. Thus no
reduction modulo $g$ occurs in the comparison. If $e=j-1$
the first term on the right is zero in the quotient.

For the original operators apply $Y$ to the vector
\eqref{eq:lasth} and expand its coefficient $h$. The identity
\eqref{eq:lastid} holds on $v$ by reordering, with expanded
length at most $L+2H+JH+1\le t$. The first term for
$e=j-1$ is now zero because $P^jv=0$. It follows that $Y$ and
$Y'$ agree on \eqref{eq:lasth}. The only remaining dimensions
number
\[
 Ldj-L(d-1)j-(L-e_p)j=e_p j .
\]
This argument includes $d=1$, when there are no earlier rows.
\end{proof}

The use of $h$ in \eqref{eq:lasth} avoids a possible large
degree in the inverse of $h$ modulo $g$. A bound on the
degree of $h$ gives no comparable bound on that inverse. For
example, the inverse of $x$ modulo $x^L-1$ is $x^{L-1}$.
Even in this case multiplying the comparison vectors by $x$
loses at most one column.

\subsection{The local curve estimate}

\begin{prop}\label{prop:curve}
Suppose the hypotheses of Section~\ref{sec:curve} hold with
$L>2H^2+H$. For $M_J=\ker P^J$ there is an exact model on a
subspace $M'\subset M_J$ with local cost at most
\begin{equation}\label{eq:curvecost}
 J(\tau n+2z+LH)+\frac{H}{L}\dim M_J,
 \qquad z=\left(\binom t2+b_D\right)r.
\end{equation}
Here codimension is taken inside $M_J$ and the maps are
compared into $V$.
\end{prop}

\begin{proof}
Use Proposition~\ref{prop:lift} and identify each selected
array with the quotient of the corresponding admissible
height. By Lemma~\ref{lem:boundary}, the rank fractions of
the changes on the array are bounded by
\[
 \frac1L,\qquad \frac{e_p}{Ld}.
\]
Both are at most $H/L$. Add these costs on the independent
arrays, use $\dim M'\le\dim M_J$, and add the codimension in
\eqref{eq:liftloss} with $d\le H$.
\end{proof}

In particular there is no requirement that $M_J$ be invariant
for $A$ or $B$. The projection onto $M_J$ from
Corollary~\ref{cor:power} will control the error on its
complement. The comparison on $M'$ has already accounted for
the full original images.

\subsection{The hyperbola}

Consider $p=xy-1$ and $u=xy$. Here $d=1$, $h=x$ and the
curve has no point with $x=0$. The formula for $y$ would
naturally involve $x^{-1}$. Instead the basis for a height
$j$ array is
\[
 x^a(xy-1)^e,\qquad 0\le a<L,\quad 0\le e<j.
\]
We can take $g=x^L-1$. For $a=0,\ldots,L-2$, multiplication
by $y$ is compared on $x^{a+1}p^e$ using
\[
 y x^{a+1}p^e=x^a p^e+x^a p^{e+1}.
\]
The term at $e+1=j$ is zero. Exactly one column per level is
uncontrolled. This illustrates the simultaneous roles of the
coefficient $h$ and the nilpotent parameter $p$. A quotient
on the reduced hyperbola would omit the second term for all
$e$ and could change a large part of the array.

\section{An explicit modulus}\label{sec:scales}

We put the estimates together in a finite recursion. The
recursion is deliberately conservative. A smaller defect on
a remainder can require much larger powers at the preceding
separation. This changes the permitted joint kernels and thus
the number of preceding point separations. We give all
parameters in the order in which they can be chosen.

\subsection{Fixed widths and the number of curve steps}

Fix the integers $D\ge1$ and $K\ge16$ of
Theorem~\ref{thm:C}. Set
\begin{equation}\label{eq:params}
 \begin{aligned}
 \theta&=1/K, & a&=K+D+1, & b&=aD+K+1,\\
 H&=a+b, & L&=2H^2+H+HK+1, & s_0&=L+H+D,\\
 B_0&=B(s_0), & \gamma&=\theta/(2H), &
 R&=\ceil{1/\gamma},\\
 \omega&=\theta/(R+1).
 \end{aligned}
\end{equation}
The two rectangle widths $a,b$ satisfy the hypotheses of
Lemma~\ref{lem:rectunit}. The curve width satisfies
$L>2H^2+H$. Both types of arrays have boundary fraction at
most $\theta$. The joint kernel test always uses degree bound
$B_0$. Its tolerance will vary.

Each curve step takes at least $\gamma n$ dimensions by
Lemma~\ref{lem:factor}, so there can be at most $R$ such
steps. A \emph{phase} consists of several point separations
followed, if necessary, by one curve step. There may be a
terminal phase ending with a small remainder or a rectangle
packing. In each phase $\omega n$ will bound the sum of the
point costs, including the cost of their projections. Another
$2\omega n$ will be available for the curve step apart from
the boundary fraction.

\subsection{One phase in reverse order}

Let $\beta$ be the desired defect bound, in units of $n$,
after the curve step, with $0<\beta\le\omega$. We define an
input threshold $\Psi(\beta)$ for the whole phase. The
constants $b_D=(D+1)^2$ and $C_D=4+(D+1)^3$ are those of
Section~\ref{sec:rank}.

Begin at the curve step. Put
\begin{equation}\label{eq:curveparams}
 \begin{split}
 \alpha&=\beta/(100 C_D),\qquad J_*=J(\alpha),\\
 \tau&=\omega/(8J_*),\\
 t_*&=B_0+2J_* H+2s_0+2,\\
 e&=\min\{\tau/8,\alpha/2,\gamma/4\},\\
 \sigma&=\frac{e}{1+\binom{t_*}2+b_D+ab+LH}.
 \end{split}
\end{equation}
The number $\sigma n$ is the largest defect we allow when
the point separations have finished. The power chosen for
the curve can be any of the powers guaranteed by
Corollary~\ref{cor:power}, at most $J_*$. The bound $\tau$
allows for the factor $J_*$ in \eqref{eq:curvecost}.

Now prepare the point separations for this value of $\tau$.
There will be at most $P_*=\ceil{1/\tau}$ such steps. Set
$\rho_{P_*}=\sigma$. In decreasing order
$i=P_*-1,\ldots,0$, define
\begin{equation}\label{eq:pointparams}
 \begin{split}
 \xi_i&=\min\left\{\frac{\rho_{i+1}}{100 C_D},
                 \frac{\omega}{100(P_*+1)}\right\},\\
 J_i&=J(\xi_i),\qquad t_i=4B_0J_i+D+2,\\
 \rho_i&=\frac{\xi_i}{1+\binom{t_i}2+b_D+(B_0J_i)^2}.
 \end{split}
\end{equation}
Finally set
\[
 \Psi(\beta)=\rho_0 .
\]
In particular
\begin{equation}\label{eq:monotone}
 0<\Psi(\beta)=\rho_0\le\rho_i\le\sigma<\beta .
\end{equation}
Except for $\theta,\gamma,\omega$ and the widths, the
parameters just introduced depend on the output tolerance
$\beta$. We will use the entire list for the corresponding
phase only.

\subsection{The final recursion}

Define
\begin{equation}\label{eq:delta}
 \boxed{\quad
 \beta_R=\omega,\qquad
 \beta_j=\Psi(\beta_{j+1})\ (0\le j<R),
 \quad\delta(D,K)=\beta_0 .
 \quad}
\end{equation}
Equations \eqref{eq:params}--\eqref{eq:delta} use integer
arithmetic, positive rational operations, ceilings, powers of
two and finite loops with specified lengths. This defines a
positive rational number without choosing a field or testing
any matrix. The sizes of the integers involved preclude any
claim of a useful numerical threshold at ordinary dimensions.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[font=\small]
\node[draw=ink,rounded corners,fill=ink!5,minimum width=2.0cm,minimum height=1cm] (a) at (0,0) {$\rho_0=\beta_j$};
\node[draw=ink,rounded corners,fill=ink!5,minimum width=2.6cm,minimum height=1cm] (b) at (5,0) {$\sigma=\rho_{P_*}$};
\node[draw=ink,rounded corners,fill=ink!5,minimum width=2.0cm,minimum height=1cm] (c) at (10,0) {$\beta_{j+1}$};
\draw[sea,thick,->] (a.east)--node[above]{points}(b.west);
\draw[sea,thick,->] (b.east)--node[above]{curve}(c.west);
\draw[rust,thick,->] (c.south)--++(0,-.8)-| (a.south);
\node[rust,below] at (5,-1.35) {choose tolerances in reverse};
\end{tikzpicture}
\caption{A phase with a curve step. The forward arrows show
upper bounds for the allowed defect, normalized by the
original dimension. There may be fewer than $P_*$ point
separations.}
\label{fig:phase}
\end{figure}

\subsection{Accounting for small dimensions}

Suppose the input has $r_\PP(A,B)\le\delta(D,K)n$. If the
absolute defect is zero there is nothing to change. Otherwise
it is at least one, so
\begin{equation}\label{eq:small}
 \frac1n\le\delta(D,K).
\end{equation}
This inequality continues to hold even when the remainder
has zero defect. It controls the integer losses $ab$ and $Ld$
in the packing lemmas. In particular, in every phase
$\delta(D,K)\le\sigma$ by \eqref{eq:monotone}. For any
pair on a remainder with defect $r\le\sigma n$ we have
\begin{equation}\label{eq:smallerrors}
 \left(1+\binom{t_*}2+b_D\right)r+ab+LH
 \le e n .
\end{equation}
Here both terms independent of $r$ have been controlled by
\eqref{eq:small} with the same original denominator. This
avoids any separate lower bound on the size of a particular
summand.

\section{Proof of finite correction}\label{sec:assembly}

Assume \eqref{eq:small} and start a phase with output
tolerance $\beta$ and defect at most $\Psi(\beta)n$.
We use the abbreviations of \eqref{eq:curveparams} and
\eqref{eq:pointparams}. The current pair is denoted by $A,B$,
including after passage to a remainder.

\subsection{Point separations in forward order}

At step $i$, beginning with $i=0$, suppose the defect on the
current space is at most $\rho_i n$. Stop the point
separations if \eqref{eq:joint} holds at $(B_0,\tau)$.
Otherwise take a witness, and apply Corollary~\ref{cor:point}
with $\alpha=\xi_i$. This gives a summand of dimension at
least $\tau n$ and an exact model on a subspace of the
summand. Its local cost is at most $\xi_i n$ by the
definition of $\rho_i$. The maximum $\lambda_i$ of the two
commutator ranks with the projection satisfies
\begin{equation}\label{eq:pleak}
 \lambda_i\le8\left(\xi_i n+\binom{t_i}2\rho_i n\right)
 \le16\xi_i n.
\end{equation}
Compress to the kernel of the projection. By
\eqref{eq:compress} the defect there is at most
\[
 (\rho_i+16 C_D\xi_i)n
 \le(1+16 C_D)\xi_i n\le\rho_{i+1}n .
\]
The induction is therefore valid whenever a point separation
is performed.

Since each removes at least $\tau n$ dimensions, after at
most $P_*$ separations the joint test holds. If $P_*$
separations occur, the remaining dimension is zero, by
$P_*\tau\ge1$. If the process stops earlier, the defect bound
is at most $\sigma n$ by \eqref{eq:monotone}. The total local
cost including all projection contributions is at most
\begin{equation}\label{eq:pointbudget}
 \sum_{i<P_*}17\xi_i n\le\omega n .
\end{equation}
This estimate charges a projection only once, on the entire
remainder in that step. It follows by successively applying
Lemma~\ref{lem:sum}, beginning with the last separation.

\subsection{The two terminal cases}

Write $N$ for the dimension left in the phase and $r$ for the
current absolute defect. If $N\le3\theta n$, take the zero
model on this remainder, charging $N$. Otherwise $N>3\theta n$
and $r\le\sigma n\le\theta n$.

If \eqref{eq:short} holds, the observations before
Lemma~\ref{lem:factor} show that all equation polynomials are
zero and $u$ is nonzero. Use the rectangle construction with
the fixed $a,b$ from \eqref{eq:params}. Its $\nu$ is less
than $\theta n$ because all monomials of the rectangle have
total degree below $H$. Since $a+b\le t_*$, the cost in
\eqref{eq:freecost} is at most
\[
 \theta n+e n+\theta N\le 3\theta n
\]
by \eqref{eq:smallerrors}. This ends the procedure. Only one
terminal charge is made during the whole construction.

\subsection{The curve step}

In the remaining case \eqref{eq:short} fails. Since
\[
 \left(1+\binom H2\right)r\le e n<\gamma n,
\]
Lemma~\ref{lem:factor} supplies an irreducible $p$ of degree
at most $H$ with $\nul p[A,B]\ge\gamma n$ and $p\nmid u$.
Take the exponent $J$ and projection furnished by
Corollary~\ref{cor:power} with the present $\alpha$. Then
$1\le J\le J_*$, and the projection has image
$M_J=\ker p[A,B]^J$ of dimension at least $\gamma n$.
Its commutators with the current pair have ranks bounded by
\[
 \lambda\le 2\alpha n+2e n\le 4\alpha n .
\]
Consequently the defect after compression to the complementary
space is at most
\begin{equation}\label{eq:curvebudget}
 (\sigma+4 C_D\alpha)n\le\beta n .
\end{equation}

We can apply Proposition~\ref{prop:curve} on the space before
this compression. The required joint kernel test holds from
the end of the point separations. Its degree bound is exactly
$B_0$, and the length $t$ in \eqref{eq:st} is at most $t_*$.
Thus $z\le en$ and $LH\le en$. The first term in
\eqref{eq:curvecost} is bounded by
\[
 J_*(\tau+3e)n\le 2J_*\tau n\le\omega n .
\]
The second is at most $\theta\dim M_J$. Including the
projection cost $\lambda\le\omega n$, the curve step therefore
charges at most
\begin{equation}\label{eq:curvecharge}
 2\omega n+\theta\dim M_J .
\end{equation}
The summand and the complementary space are genuine direct
summands of the current vector space. The estimate compares
the model on the summand with maps into that full current
space, so there is no further error term on returning from the
quotient algebra.

\subsection{End of the recursion}

\begin{proof}[Proof of Theorem~\ref{thm:C}]
Take $\delta(D,K)$ from \eqref{eq:delta}. As observed in
Section~\ref{sec:scales}, if the initial defect is positive
then \eqref{eq:small} holds. Start the phases with $j=0$.
Phase $j$ uses the output bound $\beta=\beta_{j+1}$ and has
input bound $\Psi(\beta)=\beta_j$. It either terminates or
performs a curve step and has the required input bound for
the next phase by \eqref{eq:curvebudget}.

If $R$ curve steps are performed, the original $n$ dimensions
have all been removed, since $R\gamma\ge1$. Thus the
recursion stops without needing a phase with index $R$.
There is no assumption that low-degree tests persist from
one phase to the next. They are performed anew on the
compressed matrices with the tolerance for that phase.

Take the direct sum of all the resulting exact models. Iterating
Lemma~\ref{lem:sum} shows that the cost on the original space
is bounded by the sum of the charges in
\eqref{eq:pointbudget} and \eqref{eq:curvecharge} and the one
possible terminal charge. The sum of the dimensions of all
removed curve spaces is at most $n$. We obtain
\[
 \mathcal E_V(M,X,Y)\le
 3R\omega n+\theta n+3\theta n\le 7\theta n .
\]
This implies the bound stated in the theorem. If the initial
defect is zero, use the original model. All complements,
generator choices, polynomial factorizations and finite
quotients were taken over $F$.
\end{proof}

The proof of Theorem~\ref{thm:A} is now complete by
Corollary~\ref{cor:rational}. Its modulus can be used even
when the defect threshold is required uniformly over the
four possible patterns of invertibility.

\section{Admissible dimensions and closed points}\label{sec:arith}

We now prove Theorem~\ref{thm:D}. The sufficiency direction
reserves a bounded number of dimensions before correcting the
pair. Removing a few dimensions \emph{after} the correction
could destroy the model, since a module may be simple of very
large dimension.

\subsection{Reserving space}

\begin{lem}\label{lem:reserve}
Fix $D,c\ge1$, $K\ge16$ and write $\delta_*=\delta(D,K)$.
Suppose the dimension $n$ and the system $\PP$ satisfy
\begin{equation}\label{eq:reserve}
 m\in S(\PP),\quad 0\le m\le n-c
 \quad\Longrightarrow\quad n-m\in S(\PP).
\end{equation}
If
\begin{equation}\label{eq:reserve2}
 r_\PP(A,B)\le\delta' n,\qquad
 \delta'=\min\left\{\frac1{Kc},
                \frac{\delta_*}{4(1+2C_D c)}\right\},
\end{equation}
then an exact model on $V$ exists with both changes of rank
at most $12n/K$.
\end{lem}

\begin{proof}
Assume $r_\PP(A,B)\ge1$, so that $1/n\le\delta'$ and
$c\le n/K$. Write $V=U\oplus L$ with $\dim L=c$. Deleting
the two off-diagonal blocks of each operator costs rank at
most $2c$, since one has domain of dimension $c$ and the other
has range of dimension at most $c$. For the compressed pair
on $U$, \eqref{eq:defchange} bounds the defect by
\[
 \delta'n+2C_Dc
 \le (1+2C_Dc)\delta'n
 \le\delta_* n/4\le\delta_*\dim U.
\]
Use Theorem~\ref{thm:C} on $U$. We obtain an exact model on
$M\subset U$ of dimension $m$, with cost at most
$8(n-c)/K$. By \eqref{eq:reserve} an exact model of dimension
$n-m$ exists. Place it on a complement of $M$ in $V$.

Comparing the maps on $M$ with the original pair costs at
most the errors of the compressed pair plus $c$ to account
for the discarded component in $L$. The remaining columns
cost at most $n-m=(n-c-m)+c$. Hence each change has rank
at most $8(n-c)/K+2c\le 10n/K$. In the zero defect case
the claim holds directly.
\end{proof}

If every dimension at least $c$ is admissible then
\eqref{eq:reserve} holds, with no need for restrictions on
$n$. For small $n$ the hypothesis \eqref{eq:reserve2} forces
the defect to vanish.

\subsection{The dimension monoid}

For a closed point $\mathfrak m$ let
$k(\mathfrak m)=\A_\PP/\mathfrak m$. We recall a short
argument that the extension $k(\mathfrak m)/F$ is finite.
Indeed a field generated as an algebra by finitely many
elements admits a maximal algebraically independent sublist
$t_1,\ldots,t_l$ of the generators. The remaining generators
are algebraic over $F(t_1,\ldots,t_l)$. Clearing the denominators
in their monic equations shows that the field is integral
over
\[
 F[t_1,\ldots,t_l,1/q]
\]
for one nonzero polynomial $q$. This uses the elementary
fact that finitely many integral generators span a finite
module by bounded powers. Every element of this module algebra
is integral by the determinant identity for multiplication on
a finite generating set.

A domain over which a field is integral must itself be a
field. For a nonzero $a$ in the domain use a monic equation
for $1/a$ and multiply by one fewer power of $a$ than the
degree of the equation to express $1/a$ in the domain.
If $l>0$ the displayed ring is not a field. The nonconstant
polynomial $1+t_1q$ is coprime to $q$, so it has no inverse
in that localization. Thus $l=0$, giving finiteness.
In the determinant argument just used, if $m_1,\ldots,m_k$
generate the algebra as a module and $zm_i=\sum a_{ij}m_j$,
then $\det(zI-(a_{ij}))$ kills every $m_i$ by multiplication
with the adjugate. It therefore kills $1$, as required.

\begin{prop}\label{prop:monoid}
The monoid $S(\PP)$ is generated by the degrees of the
closed points of $\A_\PP$.
\end{prop}

\begin{proof}
A residue field is a model by multiplication by the images
of $x,y$. Direct sums realize all finite sums of the degrees.
Conversely take a nonzero finite-dimensional model. A maximal
proper invariant subspace for the algebra action exists by
finite dimension. Its quotient is simple. Any nonzero vector
in the quotient generates it, and the map from $\A_\PP$
given by the action on this vector has kernel a maximal
ideal, by commutativity. The quotient therefore contributes
the degree of a closed point. Continue with the invariant
subspace, using induction on dimension.
\end{proof}

Invariance under the original coordinates in an exact model
also gives invariance under the inverse of $u$. Indeed, on a
finite-dimensional invariant subspace multiplication by the
unit is injective and hence surjective. Thus one can equally
use a common invariant flag for the two coordinate maps.

If $S$ is an additive submonoid containing a positive integer,
let $d$ be the gcd of its positive elements. Then $S$ contains
every sufficiently large multiple of $d$. Here is a proof
that does not assume a finite generating list. Divide by $d$
and choose a positive element $a$ in the divided monoid.
Its image modulo $a$ is an additive submonoid of a finite
group and hence a subgroup. It is the whole group since the
gcd is one. Choose one representative in the divided monoid
of each residue class. Every integer at least the largest of
these representatives can be obtained by adding nonnegative
multiples of $a$ to one of them. Multiply back by $d$.

\subsection{A small model over the original field}

To prove necessity uniformly over a varying family, we need
one bounded positive dimension for every nonempty system.
Here is a plane argument using only the earlier elimination
lemma.

\begin{lem}\label{lem:small}
Every nonempty system of degree at most $D$ has a model of
some dimension $m$ with
\[
 1\le m\le b(D)=4(D+1)^4 .
\]
\end{lem}

\begin{proof}
We use the following elementary supply of scalars. For any
integer $l\ge1$ there is an extension of degree at most $l+1$
with more than $l$ elements. For an infinite field take the
field itself. For $|F|=q<\infty$, the roots of
$T^{q^{l+1}}-T$ in a splitting field are distinct because the
derivative is $-1$. They form a field containing $F$ by the
Frobenius identities and closure under inversion. The number
of elements is $q^{l+1}$, so its dimension over $F$ is $l+1$.

Suppose first all $h_i$ vanish as polynomials. Then $u\ne0$
by nonemptiness. Over a field with more than $D$ elements
there is a point at which $u$ is nonzero. Choose a value of
$x$ where some nonzero coefficient in $y$ does not vanish,
and then a value of $y$ avoiding the roots. The extension
bound just proved gives a model by multiplication on a field
of degree at most $D+1$.

Otherwise take a solution $(a,b)$ in an extension field and an
irreducible factor $p$ of a nonzero equation vanishing at that
solution. Such a factor exists because evaluation takes values
in a field. We have $p\nmid u$. If some $h_i$ is coprime to
$p$, Lemma~\ref{lem:elim} gives nonzero univariate polynomials
of degrees at most $2D^2$ vanishing respectively at $a,b$.
Thus $F(a,b)$ has degree at most $4D^4$, and multiplication
on that field gives a model.

In the remaining case $p$ divides every $h_i$. Arrange
$\deg_y p>0$ by interchanging coordinates if necessary.
Write $h(x)$ for the leading coefficient. Elimination
between $p$ and $u$ gives a nonzero $f(x)$ in their ideal of
degree at most $2D^2$. Choose a finite extension of degree at
most $2D^2+D+1$ with more than $2D^2+D$ elements and choose
$a'$ there with $f(a')h(a')\ne0$. The polynomial $p(a',y)$
has positive degree at most $D$, so has a root $b'$ over
a further extension of degree at most $D$, by adjoining a
root of any irreducible factor. The ideal identity for $f$
shows $u(a',b')\ne0$, and all the equations hold. The degree
of the final extension is at most $D(2D^2+D+1)$.

All three bounds are at most $b(D)$. In each case the
extension is used to obtain matrices over $F$, by taking the
linear action of multiplication on an $F$-basis.
\end{proof}

\subsection{Proof of the criterion}

\begin{proof}[Proof of Theorem~\ref{thm:D}]
An empty system has no exact model of positive dimension by
Proposition~\ref{prop:monoid}. Its normalized defect is
therefore strictly greater than $\delta(D,16)$, since
Theorem~\ref{thm:C} at $K=16$ would retain at least half the
dimension. This assertion also holds for the zero algebra.

Suppose first that the family has the stated common
conductor bound $c$. Choose $K\ge\max\{16,12/\eps\}$ and
use the smaller of \eqref{eq:reserve2}'s threshold and
$\delta(D,16)$. Empty systems have no input of such small
defect. In every other system condition \eqref{eq:reserve}
holds, and Lemma~\ref{lem:reserve} gives the required model.

Conversely fix any stability threshold $\delta>0$ for
$\eps=1/2$. For each nonempty system take a model of dimension
$m\le b(D)$ using Lemma~\ref{lem:small}. Given $n$, take as
many copies of this model as fit in dimension $n$, and use
two zero maps on the remaining space of dimension less than
$m$. Every defining error has rank at most the remaining
dimension, and the nullity of the unit test also has this
bound. For $n\ge \ceil{b(D)/\delta}$ the hypothesis of
stability holds. An exact model of dimension $n$ must exist.
This gives a common conductor bound.

For a single nonempty system, the monoid argument following
Proposition~\ref{prop:monoid} identifies cofiniteness with
gcd one. The proposition identifies the gcd with the gcd of
the closed point degrees.
\end{proof}

\begin{cor}[Correction at admissible sizes]\label{cor:admissible}
For each fixed nonempty plane system there is same-size
stability when the input dimensions are restricted to
$S(\PP)\setminus\{0\}$.
\end{cor}
\begin{proof}
Write $d=\gcd S(\PP)$. Choose $c$ such that every multiple
of $d$ at least $c$ lies in $S(\PP)$. If $n,m\in S(\PP)$
and $m\le n-c$, then $n-m$ is such a multiple. Apply
Lemma~\ref{lem:reserve}.
\end{proof}

This conclusion permits arbitrary multiplicities and singular
points. The dimension argument uses only the simple factors,
while the earlier correction argument keeps track of the
nonreduced structure needed for the distance bound.

\section{Consequences for presentations and rank limits}\label{sec:present}

We give two applications of the size control. The first
translates the large-subspace theorem into the usual coordinate
convention for matrices of unequal sizes. The second concerns
homomorphisms to a quotient of products of matrix rings.

\subsection{Comparison using zero padding}

If $m\le n$ and $S\in M_m(F)$ let $\widehat S$ denote the
$n$ by $n$ matrix with $S$ on the first $m$ coordinates and
zero on the last $n-m$. Taking a model on an arbitrary
subspace does not immediately produce a comparison of this
form, because a change of basis can have large rank distance
from the identity. We record the exact cost of moving the
model.

\begin{lem}\label{lem:pad}
Let $M\subset F^n$ have codimension $k$, let $m=n-k$, and
write $U=F^m\oplus0$. There is an isomorphism
$J\colon U\to M$ such that for every operator $T$ on $F^n$
and every operator $S$ on $M$, setting $S_0=J^{-1}SJ$ gives
\begin{equation}\label{eq:pad}
 \rk(T-\widehat S_0)\le \rk(T|_M-S)+3k.
\end{equation}
The same $J$ works for every member of a tuple.
\end{lem}

\begin{proof}
Choose $J$ to be the identity on $U\cap M$, by extending
a common basis to bases of the two spaces. The inclusion
$\iota\colon U\hookrightarrow F^n$ then has
$\rk(\iota-J)\le k$, where $J$ is viewed as taking values in
$F^n$. On $U$ write
\[
 T\iota-\iota S_0=T(\iota-J)+(TJ-JS_0)+(J-\iota)S_0 .
\]
The middle term has rank $\rk(T|_M-S)$. The other two terms
have rank at most $k$ each. The last $k$ coordinates of the
domain cost at most $k$ more.
\end{proof}

Theorem~\ref{thm:C} and Lemma~\ref{lem:pad} give a bound of
$24n/K$ on the differences of the zero-padded matrices and
the original ones. All models are over $F$ and the corrected
dimension $m$ satisfies $n-8n/K\le m\le n$.

\subsection{An extra generator for the inverse}

The algebra $\A_\PP$ has a finite unital associative
presentation with generators $x,y,z$ and relations
\begin{equation}\label{eq:inv}
 xy-yx=0,\quad h_i(x,y)=0,\quad u(x,y)z=1,\quad zu(x,y)=1 .
\end{equation}
The last two relations force $z$ to commute with $x,y$, since
these commute with $u$. For example
$zx=zxu z=zu xz=xz$. For a near solution use the indicated
ordered representatives for $h_i,u$. Its absolute defect $r_0$
is the maximum rank of the left sides minus the right sides
of these relations.

\begin{prop}\label{prop:inverse}
Suppose $(A,B,C)$ has $r_0\le\delta(D,K)n$ for
\eqref{eq:inv}. There is an exact triple $(X,Y,Z)$ in
dimension $m$ with $n-8n/K\le m\le n$ and
\[
 \begin{split}
 \max\{\rk(A-\widehat X),\rk(B-\widehat Y)\}&\le24n/K,\\
 \rk(C-\widehat Z)&\le r_0+(24C_D+8)n/K .
 \end{split}
\]
\end{prop}

\begin{proof}
Write $U=u[A,B]$. The identity
$\rk(UC)\ge n-\rk(UC-I)$ implies $\nul U\le r_0$ by the
product rank bound. Apply Theorem~\ref{thm:C} and
Lemma~\ref{lem:pad} to get $X,Y$. Put $Z=u(X,Y)^{-1}$ and
$U_0=u[\widehat X,\widehat Y]$. Its first block is $u(X,Y)$,
and its second is $u(0,0)I_{n-m}$. Thus
$\widehat ZU_0=E$, the first coordinate projection of
rank $m$. In particular the constant term of the polynomial
creates no error on the first block. Now
\[
 E C-\widehat Z=\widehat Z(U_0 C-I).
\]
The right side has rank at most $r_0+\rk(U_0-U)$, which
is bounded using \eqref{eq:polychange}. Add the rank of
$(1-E)C$, at most $8n/K$, to prove the claim.
\end{proof}

There is a corresponding same-size statement. If the pair
can be corrected in size $n$ at cost $\eta n$ per matrix, use
$Z=u(X,Y)^{-1}$ to obtain
\[
 \rk(C-Z)\le r_0+C_D\eta n .
\]
This follows by the same calculation with $E=I$.

\subsection{Changing a finite presentation}

For a system of relations in a free associative algebra, call
a tuple an $\eta$-solution when the rank of every evaluated
relation is at most $\eta n$. In this paragraph a relation
is written as a polynomial equal to zero. Say that such
a system has \emph{downward stability} if for every
$\eps>0$ a sufficiently accurate $\eta$-solution is within
rank $\eps n$ per generator of a zero-padded exact solution
of some size $m\le n$ with $n-m\le\eps n$. This is one
direction of the dimension flexibility used in
\cite{BBG}.

\begin{cor}\label{cor:presentation}
Every finite unital associative presentation of $\A_\PP$ has
downward stability. It has same-size stability if and only
if the system is empty or the closed point degrees have gcd
one.
\end{cor}

\begin{proof}
For \eqref{eq:inv} downward stability follows from
Proposition~\ref{prop:inverse}, first choosing $K$ large and
then choosing the input defect small. For same-size stability,
sufficiency follows from Theorem~\ref{thm:D} and the preceding
inverse estimate. Necessity in the nonempty case follows by
padding copies of a fixed model by fewer than its dimension
of zero coordinates as in the proof of Theorem~\ref{thm:D}.
All the relations, including those with a constant term, have
errors supported on that last space.

For clarity, we give the transfer between presentations,
specializing the substitution argument of
\cite[Theorem 4.1]{BBG}. Suppose two finite presentations
have tuples of formal generators $\mathbf x,\mathbf w$ and
lists of relations $\mathbf f,\mathbf g$. Choose lists of
noncommutative polynomials $\mathbf P(\mathbf w)$ and
$\mathbf Q(\mathbf x)$ representing mutually inverse algebra
isomorphisms. Each entry of
\[
 \mathbf f(\mathbf P(\mathbf w)),\qquad
 \mathbf Q(\mathbf P(\mathbf w))-\mathbf w
\]
lies in the two-sided ideal generated by the $g_j$. Express
each as a finite sum of terms $a g_j b$. On an $\eta$-solution
$\mathbf W$ to $\mathbf g$ every entry of these two lists has
rank at most $C\eta n$, for a fixed $C$ given by the maximum
number of summands.

Apply stability for $\mathbf f$ to
$\mathbf P(\mathbf W)$, with error goal $\lambda n$.
We get $\mathbf X$ of size $m$, where $n-m\le\lambda n$.
Then $\mathbf Q(\mathbf X)$ solves $\mathbf g$ exactly,
since $\mathbf g(\mathbf Q(\mathbf x))$ lies in the ideal
of $\mathbf f$. By telescoping the words of $\mathbf Q$,
the change from $\mathbf Q(\mathbf P(\mathbf W))$ to
$\mathbf Q(\widehat{\mathbf X})$ costs at most $C'\lambda n$
per entry for some fixed $C'$. Passing to
$\widehat{\mathbf Q(\mathbf X)}$ costs at most $n-m$ per
entry, accounting for constants. The total per-entry change
is at most
\[
 C\eta n+(C'+1)\lambda n.
\]
First choose $\lambda$ and then $\eta$ small enough for the
target accuracy and the stability hypothesis. For same-size
stability take $m=n$ throughout. Interchanging the two
presentations proves both directions.
\end{proof}

This applies in particular to every quotient of $F[x,y]$
given by finitely many equations and to localization at
finitely many elements, using their product for $u$. The
thresholds for an arbitrary choice of new generators may
depend on the chosen presentation. The degree-uniform
statement applies directly in the two coordinates.

\subsection{Lifting in normalized rank}

Let $(F_i,n_i)$ be any sequence of fields and positive sizes.
Let $\mathcal I$ be the set of matrix sequences whose
normalized ranks tend to zero and form
\[
 \mathcal R=\left(\prod_i M_{n_i}(F_i)\right)/\mathcal I .
\]
The rank inequalities make $\mathcal I$ a two-sided ideal.
A class represented by $T_i$ is a unit if and only if
$\nul T_i/n_i\to0$. Necessity follows by comparing a product
with the identity. For sufficiency, choose a complement of
$\ker T_i$ and send the kernel isomorphically onto a
complement of $\im T_i$, retaining $T_i$ on the chosen
domain complement. The resulting invertible matrices represent
the same class.

\begin{cor}\label{cor:liftlimit}
Every commuting pair in $\mathcal R$ has commuting lifts in
the product ring. If either class is a unit, the corresponding
lift can be taken to be a unit of the product. Both conditions
can be imposed together.
\end{cor}

\begin{proof}
Take any representatives and first make the unit representatives
invertible as just described. Their commutator still has
normalized rank tending to zero. For each $i$ choose a commuting
pair minimizing the maximum normalized change subject to the
requested invertibilities. The identity pair is an available
candidate. For each fixed positive $\eps$, Theorem~\ref{thm:A}
bounds the chosen changes by $\eps$ for all sufficiently large
$i$. Thus the new pair represents the given classes.
\end{proof}

The argument also works with convergence along an ultrafilter.
With one fixed field $F$, the same conclusion for a prescribed
list of plane equations and units holds whenever the locus has
an $F$-point, by Corollary~\ref{cor:rational}. If the gcd is
one but the locus lacks a rational point, the same-size
criterion still gives lifts for all sufficiently large indices
of a sequence of defects tending to zero. Some initial sizes
may be inadmissible. This last distinction matters in a
product ring, where even the finitely many initial equations
would have to hold exactly.

\subsection{Two generators in groups and Lie algebras}

There are two different meanings of uniformity in stability
questions. The constant in Theorem~\ref{thm:A} is uniform in
the dimension and the field. For a group one can also ask to
control the error simultaneously at every group element. For
the latter notion see Bachner \cite[\S2.1]{Bachner}. The
presentation of $\Z^2$ gives the following finite-set statement.

\begin{cor}\label{cor:boundedwords}
For every positive integer $l$ and every $\eps>0$ there is
a $\delta>0$ independent of $n,F$ such that if
$A,B\in\GL_n(F)$ have $d_n(AB,BA)\le\delta$, then a
homomorphism $\phi\colon\Z^2\to\GL_n(F)$ exists with
\[
 d_n(A^i B^j,\phi(i,j))\le\eps\qquad(|i|+|j|\le l).
\]
\end{cor}

\begin{proof}
Choose commuting invertible approximants $X,Y$ at tolerance
$\eps/l$ and set $\phi(i,j)=X^iY^j$. For invertible $S,T$,
\[
 \rk(S^{-1}-T^{-1})=\rk(S^{-1}(T-S)T^{-1})=\rk(S-T).
\]
Thus the same two bounds hold for inverse letters and
\eqref{eq:tel} applies.
\end{proof}

Here the tolerance depends on $l$. In fact the products
$A^i B^j$ of an almost commuting pair can have a large error
in the group law at long words, as illustrated in
Section~\ref{sec:lower}.

For an abelian Lie algebra of dimension two, linearity gives
a stronger assertion. Equip the vector space $F^2$ with
zero bracket and $M_n(F)$ with its commutator bracket. Write
$\nu_n(T)=\rk(T)/n$.

\begin{cor}\label{cor:lie}
For every $\eps>0$ there is a $\delta>0$ independent of
$F,n$ such that every $F$-linear map $\psi\colon F^2\to M_n(F)$
satisfying
\[
 \sup_{v,w\in F^2}\nu_n([\psi(v),\psi(w)])\le\delta
\]
admits a Lie algebra homomorphism $\psi_0\colon F^2\to M_n(F)$
with
\[
 \sup_{v\in F^2}d_n(\psi(v),\psi_0(v))\le\eps .
\]
\end{cor}

\begin{proof}
Let $A,B$ be the images of the standard basis. The bracket
of any two images is a scalar multiple of $[A,B]$, with
scalar the two by two determinant of the input coordinate
vectors. Thus the input supremum is exactly $d_n(AB,BA)$.
Choose commuting approximants $X,Y$ at tolerance $\eps/2$
and define $\psi_0(a,b)=aX+bY$. All brackets of this map
vanish. The sum rank inequality bounds the change at every
$(a,b)$ by $\eps$.
\end{proof}

This is strict uniform stability for linear maps from the
two-dimensional abelian Lie algebra, in the terminology of
\cite{Bachner}. The supremum follows from two scalar
coefficients, independently of their values. There is no
corresponding estimate for arbitrary group powers by linearity.

\section{Conditional rates from low-degree kernels}\label{sec:rates}

The recursion in Section~\ref{sec:scales} allows the kernel
dimensions to be arbitrary at all scales. The local estimates
give shorter bounds for input families with control of those
dimensions. We give two such statements. All rates in this
section use the normalized rank of the input commutator or
of the specified equations. No norm bounds on entries are
required.

\subsection{A rectangular test}

For $L\ge1$ define
\[
 \nu_L(A,B)=\frac1n\max\left\{
 \nul f[A,B]: f\ne0,\quad\deg_x f,\deg_y f<L
 \right\}.
\]
This maximum exists because nullities take only finitely many
values. It tests all coefficient vectors, including those
chosen as functions of the matrices.

\begin{prop}\label{prop:ratefree}
For any pair in dimension $n$, with $\Delta=d_n(AB,BA)$,
there is a commuting pair of invertible matrices with each
change of normalized rank at most
\begin{equation}\label{eq:ratefree}
 \nu_L(A,B)+\binom{2L}2\Delta+\frac{L^2}n+\frac1L .
\end{equation}
For $0<\Delta\le1$ one may take $L=\ceil{\Delta^{-1/3}}$
to bound this by $\nu_L(A,B)+13\Delta^{1/3}$.
\end{prop}

\begin{proof}
Use Proposition~\ref{prop:free} with no equations, $u=1$,
$a=b=L$ and the two cyclic shifts. On the complement put
two identity maps. For the second assertion use
$1/n\le\Delta$, $L\le 2\Delta^{-1/3}$, and
$\binom{2L}2\le2L^2$.
\end{proof}

This statement asks for both outputs to be invertible even
when both inputs are singular. For $L\ge2$ the kernel term
already dominates the nullities of both inputs divided by
$n$. Thus the estimate does not force an impossible improvement
when one matrix has a large kernel. The test can be ineffective
on an exactly commuting pair, for instance when $A=B$.
It measures the suitability of the rectangular construction.

\subsection{An asymmetric elimination estimate}

To estimate the curve construction for a fixed $p$, we need
to keep track of which polynomial has bounded degree.

\begin{lem}\label{lem:asym}
In Lemma~\ref{lem:elim}, if $\deg p\le H$ and $\deg r\le s$,
with $H,s\ge1$, the univariate degrees may be bounded by $2Hs$
and the product lengths by
\[
 b(H,s)=2Hs+2(H+s)+2 .
\]
\end{lem}

\begin{proof}
Use the same matrix of the map $(a,b)\mapsto ap+br$. With
$m=\deg_y p$ and $l=\deg_y r$ there are $l$ columns of
coefficients of $p$ and $m$ columns of coefficients of $r$.
Each term of the determinant and of each minor has $x$-degree
at most $lH+ms\le2Hs$. The coefficients in the identities
have $y$-degrees below $\max(m,l)$, and the multiplication
adds at most $\max(H,s)$ to total degree. The case of two
polynomials independent of $y$ is immediate as before. Use
the same bounds after switching the variables.
\end{proof}

For $m\ge1$ define a second test
\[
 \mu_m(A,B)=\frac1n\max_{\substack{f,g\in F[t]\setminus\{0\}\\
                          \deg f,\deg g\le m}}
 \dim(\ker f(A)\cap\ker g(B)).
\]
While the rectangular test uses the maximum nullity of
a bivariate equation, the second test measures the dimension
of small joint algebraic pieces. On an exact curve the first
test can be one even when the second is small.

\begin{prop}\label{prop:ratecurve}
Let $\PP$ have degree bound $D$, fix an irreducible polynomial
$p$ of degree at most $H\ge\max\{D,2\}$ with $p\nmid u$, and
fix $J\ge1$. Put
\[
 \lambda=\max\left\{\frac{r_\PP(A,B)}n,\
             \frac{\rk(p[A,B]^J)}n,\ \frac1n\right\}.
\]
There is a constant $C=C(H,J)$ such that for each integer
$L>2H^2+H$ there is an exact model on a subspace of $F^n$
with
\begin{equation}\label{eq:ratecurve}
 \frac{\mathcal E_{F^n}}n
 \le J\mu_{2H(L+H+D)}(A,B)
           +C L^2\lambda+\frac H L .
\end{equation}
If $\PP$ has a rational admissible point this is also a
bound for the normalized changes in size $n$.
\end{prop}

\begin{proof}
Take $s_0=L+H+D$ as before. The only uses of
$B(s_0)$ in Sections~\ref{sec:curve}--\ref{sec:close}
to control a common kernel are for $p$ paired with a polynomial
of degree at most $s_0$. Apply Lemma~\ref{lem:asym} instead.
In the proof of \eqref{eq:coprime} the joint kernel dimension
after intersecting with the common domain is bounded by
$n\mu_{2Hs_0}(A,B)$. We may thus replace $\tau n$ by this
quantity throughout, using non-strict upper bounds.

The common domain for reordering now requires length only
\[
 t'=b(H,s_0)+2JH+2s_0+2 .
\]
The terms after $b(H,s_0)$ dominate all lengths used in
\eqref{eq:maps}, the lifting step, the inadmissible height
test and the comparison \eqref{eq:lastid}. The elimination
used to define $g$ in the quotient is still the fixed one
for $p,u$ and is independent of $L$.

Apply \eqref{eq:curvecost} with these substitutions and
include the complement of $\ker p[A,B]^J$ in the discarded
space. Its dimension is at most $\lambda n$. The remaining
terms apart from $J\mu_{2Hs_0}$ and $H/L$, after division
by $n$, are bounded by
\[
 \lambda\left(1+2J\left(\binom{t'}2+b_D\right)+JLH\right).
\]
Since $t'$ is affine in $L$ with coefficients bounded in terms
of $H,J$ and $D\le H$, this is at most $C L^2\lambda$.
The last assertion follows by padding with the rational point.
\end{proof}

For example, take $L=2H^2+H+\ceil{\lambda^{-1/3}}$.
Then \eqref{eq:ratecurve} gives a bound
\[
 J\mu_{2H(L+H+D)}(A,B)+O_{H,J}(\lambda^{1/3}).
\]
For a system consisting of $p^J=0$ and a unit condition
one can use the proposition with the equation list empty
and require the quotient heights to be at most $J$, as they
already are. The resulting models satisfy $p^J=0$. This
observation gives a bound directly in terms of the power
of the ordered evaluation, even if the input defect for the
expanded equation is measured using a different ordering.
Any scalar padding of this model must of course satisfy $p=0$
as well as the unit condition.

\section{Examples and limits of exact repair}\label{sec:examples}

\subsection{A regular function with no rational unit value}

Take $F=\mathbb F_q$ and consider no equations apart from
commutation, with $u=x^q-x$. There is no rational admissible
point. In every extension of degree $m\ge2$ there is an
element $a$ outside $F$. Then $a^q-a\ne0$, and multiplication
by $a$ and by zero on that extension gives a model of
dimension $m$. The dimension monoid is
\[
 \{0,2,3,4,\ldots\}.
\]
It has conductor two. A corrected model of dimension $n-1$
cannot be completed by adding a single scalar block. The
reservation in Lemma~\ref{lem:reserve} avoids this problem.

More generally consider the family, over all fields, of
nonzero $u$ of degree at most $D$ with the equation list empty.
This family has a uniform conductor bound $D+1$. Over
infinite fields there is a rational admissible point by
the same two choices as in Lemma~\ref{lem:small}. For a finite
field, every $m\ge D+1$ gives an extension of degree $m$ with
more than $D$ elements, so multiplication on that extension
gives a model of dimension $m$. Theorem~\ref{thm:D} thus
applies uniformly even with an arbitrary nonzero polynomial
unit condition of bounded degree.

\subsection{A nonsplit finite locus}

Over $\Q$ take the equation list
\[
 (x^2-2)(x^3-2)=0,\qquad y=0
\]
and $u=1$. Neither factor has a rational root, by the
rational root test, and both are irreducible. They are
coprime, so by the polynomial B\'ezout identity the quotient
algebra is the product of the corresponding quadratic and
cubic fields. The possible dimensions are exactly the integers
$2a+3b$ with $a,b\ge0$. All integers at least two occur.
The same conclusion holds if the product equation is raised
to any fixed positive power. The nilpotent ideal generated
by the product maps to zero in every field quotient, so the
closed points do not change.

For the single factor $x^2-2$ the possible dimensions are all
even. The direct sum of $k$ copies of the quadratic module
and one zero coordinate has dimension $2k+1$ and defect
one. No exact model has that size. This remains true for
arbitrarily small normalized defect and for arbitrarily large
allowed changes. The obstruction is entirely in the set of
dimensions. On the even dimensions,
Corollary~\ref{cor:admissible} gives stability.

\subsection{One matrix cannot in general be held fixed}

We include the following elementary example of the fixed
coordinate obstruction discussed by Glebsky and Rivera
\cite[\S6]{GR}. Let the field contain $2m$ distinct nonzero
scalars $\lambda_i,\mu_j$ for $1\le i,j\le m$. Define
\[
 A=\operatorname{diag}(\lambda_1,\ldots,\lambda_m,
                       \mu_1,\ldots,\mu_m),
 \qquad
 B=\begin{pmatrix} I&C\\0&I\end{pmatrix},
 \quad C_{ij}=(\lambda_i-\mu_j)^{-1}.
\]
The upper right block of $[A,B]$ is the all-ones matrix
and all other blocks vanish. Both inputs are invertible and
the defect is $1/(2m)$.

Every matrix commuting with $A$ is diagonal, by comparison
of its individual entries. The block $C$ has rank $m$.
Indeed, a linear dependence among its columns gives a
rational function
\[
 \sum_{j=1}^m\frac{c_j}{t-\mu_j}
\]
vanishing at the $m$ distinct $\lambda_i$. With denominator
$\prod_j(t-\mu_j)$ its numerator has degree at most $m-1$,
so the numerator vanishes identically. Evaluation of this
numerator at each $\mu_j$ gives $c_j=0$. Consequently any
change of $B$ putting it in the centralizer of the unchanged
$A$ costs normalized rank at least $1/2$. This obstruction
already occurs over a fixed infinite field. The flexibility
to move both matrices is essential.

\subsection{A linear estimate with one coordinate fixed}

The previous obstruction involves a growing minimal polynomial.
We give a complementary estimate that allows arbitrary
multiplicities in that polynomial. For a product of distinct
irreducibles, a sharper fixed-coordinate estimate for
invertible inputs, with coefficient half the degree, is
recorded in \cite{C82}. We use a different bound in order to
permit nonsimple primary powers.

\begin{prop}\label{prop:fixed}
Let the minimal polynomial of $A$ be
\[
 \prod_f f^{e_f},\qquad d_f=\deg f,\qquad
 q=\sum_f d_f e_f,
\]
with distinct monic irreducibles $f$. For every $B$ there
exists $B'$ commuting with the unchanged $A$ such that, with
$r=\rk[A,B]$,
\[
 \rk(B-B')\le r\sum_f d_f\frac{e_f(e_f+1)}2 .
\]
If $B$ is invertible one can require $B'$ invertible at cost
\[
 \rk(B-B')\le r\sum_f d_f\frac{e_f(e_f+1)^2}2
 \le r\frac{q(q+1)^2}2 .
\]
\end{prop}

\begin{proof}
Make $V$ an $F[t]$-module with $t$ acting by $A$. It has
a decomposition
\begin{equation}\label{eq:module}
 V=\bigoplus_{f}\bigoplus_{j=1}^{e_f}
       (F[t]/(f^j))^{m_{fj}} .
\end{equation}
We recall the elementary derivation. The cokernel of $tI-A$
on $F[t]^n$ is the module in question, since each vector of
polynomials reduces to its evaluation at $A$ on the constant
basis vectors. The relations evaluate to zero, and the
constant vectors span the quotient and remain independent.
Polynomial row and column operations diagonalize the
presentation matrix. Indeed bring a nonzero entry of smallest
available degree to the first position. Divide the other
entries in its column and row by it and subtract multiples.
If a nonzero remainder occurs, bring it to the first position
and repeat at smaller degree. Otherwise clear the row and
column and continue on the smaller matrix. No zero diagonal
entry is possible because the module has finite dimension.
Factoring the diagonal entries and applying the univariate
Chinese remainder identity gives \eqref{eq:module}.
The largest occurring exponent of $f$ equals $e_f$ by the
annihilator of the direct sum.

Fix a summand $R^m$ of \eqref{eq:module} where $R=F[t]/(f^j)$.
For any $r$ vectors in it there is a free direct summand of
rank at most $r$ containing them. For a nonzero first vector,
write it as $f^l w$ with some coordinate of $w$ a unit. This
is possible by taking the smallest $f$-adic order of its
coordinates. The vector $w$ extends to a basis by using its
unit coordinate as pivot. Project the remaining vectors to
the complementary free module and use induction. A zero vector
can simply be omitted.

Apply this fact to the projections of an $F$-basis of
$\im[A,B]$ in every summand of \eqref{eq:module}. Taking the
sum yields a module direct summand $U$ containing the
commutator image, with at most $r$ cyclic factors of each
type $(f,j)$. Choose the corresponding module complement $W$
and let $\pi$ be the projection onto $W$ along $U$. Then
\[
 B_0=\pi B,\qquad [A,B_0]=\pi[A,B]=0,
 \qquad \rk(B-B_0)\le\dim U\le r\sum_f d_f\sum_{j=1}^{e_f}j.
\]
This proves the first bound.

Assume now that $B$ is invertible. The image of $B_0$ is
exactly $W$, so its cokernel as a module is isomorphic to
$U$. Since $B_0$ commutes with $A$, it preserves each
$f$-primary part $V_f$ of \eqref{eq:module}. On the space
$V_f/fV_f$ over the field $k_f=F[t]/(f)$ its induced map
has cokernel dimension
\[
 s_f=\dim_{k_f}(U_f/fU_f)\le e_f r .
\]
Indeed its image there is $(W_f+fV_f)/fV_f$.

Order the summands in $V_f$ by increasing $j$. The matrix on
$V_f/fV_f$ is block upper triangular. An element killed by
$f^j$ in a cyclic factor of length $l>j$ is divisible there by
$f^{l-j}$ and hence has zero image modulo $f$. Each square
diagonal block has nullity at most $s_f$. To see this for
block $j$, delete the earlier block rows and the later
block columns. Their total number is the size of the entire
matrix minus the size of this diagonal block. The remaining
matrix has only this block possibly nonzero, so its rank
bounds the full rank less the number of deletions.

A square matrix of nullity $k$ over $k_f$ can be made
invertible by adding a map of rank $k$, sending its kernel
isomorphically onto a complement of its image. For block $j$
lift this change to the corresponding free module over
$F[t]/(f^j)$ at $F$-rank cost at most $d_f j k$. Indeed
factor the change through $k_f^k$ and lift both rectangular
matrices entry by entry. The composition factors through
$k$ copies of $F[t]/(f^j)$. Make these changes on the diagonal
blocks and call the resulting module endomorphism $B'$.

The induced map on each $V_f/fV_f$ is now invertible.
Thus $V_f=B' V_f+fV_f$. Substituting this identity into the
last term repeatedly gives $V_f=B' V_f+f^{e_f}V_f=B' V_f$.
So $B'$ is invertible. The added cost beyond $B_0$ is at most
\[
 \sum_f d_f s_f\sum_{j=1}^{e_f} j
 \le r\sum_f d_f e_f\frac{e_f(e_f+1)}2.
\]
Adding the first bound gives the second. Finally $e_f\le q$
for every $f$, proving the last inequality.
\end{proof}

This estimate is linear in the commutator rank for any fixed
bound on the minimal polynomial degree, independently of $n$.
It applies in particular to arbitrary collections of Jordan
blocks of bounded lengths supported on a bounded number of
eigenvalues. The construction still works if irreducible
factors are inseparable.

\subsection{Semisimple replacements can be far away}

Let $N$ be a direct sum of $m$ nilpotent Jordan blocks of
size two, acting on a space of dimension $n=2m$. The pair
$(I+N,I)$ is invertible and commuting over every field.
Suppose $S$ is diagonalizable over an extension and
$\rk(S-I-N)\le l$. Write $T=S-I$. Then
\[
 n/2-l\le\rk T=\rk T^2\le 2l ,
\]
where the last inequality follows by telescoping and $N^2=0$.
Ranks are unchanged by scalar extension, and the middle
equality holds because $T$ is diagonalizable there.
Thus $l/n\ge1/6$. In particular a strengthened conclusion
requiring both corrected matrices to be simultaneously
diagonalizable over an algebraic closure fails even on these
exact inputs.

This is one reason that the finite quotients in the proof
keep the powers of a curve equation. A direct sum of actions
on reduced separable points would supply only simultaneously
diagonalizable replacements. The column comparisons at higher
powers allow the nilpotent behavior to survive the correction.

\section{A square-root obstruction}\label{sec:lower}

We finish with a family in which very small commutator rank
becomes large after taking powers. The comparison applies to
all commuting matrices. In particular it gives an obstruction
even when the competitors are allowed to be singular.

\subsection{Amplification by a word}

\begin{lem}\label{lem:powerlower}
For positive integers $a,b$, suppose $A',B'$ commute and
write $\eta_A=d_n(A,A')$ and $\eta_B=d_n(B,B')$. Then
\begin{equation}\label{eq:powerlower}
 d_n(A^aB^b,B^bA^a)\le 2a\eta_A+2b\eta_B .
\end{equation}
For arbitrary $A,B$ the left side is at most
$\min\{1,ab\,d_n(AB,BA)\}$.
\end{lem}

\begin{proof}
Telescoping \eqref{eq:tel} bounds the distance between
$A^aB^b$ and $(A')^a(B')^b$ by $a\eta_A+b\eta_B$. The same
bound holds in the other order. The primed products agree.
For the second bound move each of the $a$ copies of $A$
past each of the $b$ copies of $B$. Each interchange costs
at most $d_n(AB,BA)$ and the distance is at most one.
\end{proof}

For a prescribed small $\Delta$, one has
\[
 \frac{\min\{1,ab\Delta\}}{2(a+b)}
 \le\frac{\sqrt\Delta}{4}.
\]
Indeed $a+b\ge2\sqrt{ab}$ and
$\min\{1,x\}\le\sqrt x$. Thus the best possible bound
from the rectangular word \eqref{eq:powerlower} for the
maximum of the two changes is $\sqrt\Delta/4$. The following
construction attains this value in the word test.

\subsection{A shift with a changing edge map}

Fix $m\ge1$ and a finite-dimensional space $E$ of dimension
$q\ge1$. Choose an automorphism $T$ of $E$ and write
\[
 \rho=\frac{\rk(T-I)}q .
\]
Take $V$ to be the direct sum of copies $E_{i,j}$ of $E$
indexed by
\[
 (i,j)\in (\Z/m\Z)\times(\Z/2m\Z).
\]
Identify each copy with $E$ and use the representatives
$0\le i<m$, $0\le j<2m$. Define $B$ by increasing $j$ by
one, using the identity map of the copy, and define $A$ by
increasing $i$ by one. The map on that horizontal step is
the identity except when $i=m-1$. On the step from $m-1$
back to $0$ it is
\[
 T_j=\begin{cases}
 T,&0\le j<m,\\
 I,&m\le j<2m .
 \end{cases}
\]
These are invertible operators on a space of dimension
$n=2m^2 q$.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[scale=.68,every node/.style={font=\small}]
\foreach \j in {0,...,7}{
 \foreach \i in {0,...,3}{\fill[ink] (\i,\j) circle(2.3pt);}
 \draw[ink!45,->] (.07,\j)--(2.9,\j);
 \fill[ink] (5.8,\j) circle(2.3pt);
}
\foreach \j in {0,...,3}{
 \draw[rust,thick,->] (3.09,\j)--(5.7,\j);
 \node[right,rust] at (5.8,\j) {$T$};}
\foreach \j in {4,...,7}{
 \draw[sea,thick,->] (3.09,\j)--(5.7,\j);
 \node[right,sea] at (5.8,\j) {$I$};}
\draw[ink,thick,->] (-.8,1)--node[left] {$B^m$}(-.8,5);
\draw[ink,dashed] (-.45,3.5)--(7.3,3.5);
\node[right] at (7.2,1.5) {$0\le j<m$};
\node[right] at (7.2,5.5) {$m\le j<2m$};
\node[below] at (0,-.25) {$0$};
\node[below] at (3,-.25) {$m-1$};
\node[below] at (5.8,-.25) {$0$};
\end{tikzpicture}
\caption{Horizontal copies for $m=4$, with the first column
repeated on the right. A vertical step detects two changes
of the wrap map. A step of length $m$ exchanges the two halves
at every starting point.}
\label{fig:wrap}
\end{figure}

\begin{prop}\label{prop:shift}
For the shift pair the exact identities are
\[
 d_n(AB,BA)=\frac{\rho}{m^2},\qquad
 d_n(A^m B^m,B^m A^m)=\rho .
\]
The minimum of $\eta_A+\eta_B$ over commuting competitors
equals $\rho/(2m)$, even when the competitors must be
invertible.
\end{prop}

\begin{proof}
On a summand with $i\ne m-1$ the two products agree. For
$i=m-1$ their restrictions into the common target summand
differ by $T_{j+1}-T_j$. This difference is nonzero only
possibly at $j=m-1$ and $j=2m-1$, where its rank is
$\rk(T-I)$. The target summands are distinct, so the total
rank is $2\rk(T-I)$. This proves the first identity.

For the second identity, $m$ horizontal steps cross the
wrap exactly once for every starting $i$, including when
$m=1$. The power $A^m$ is therefore $T_j$ on the copy at
$(i,j)$. The power $B^m$ interchanges the two halves of the
vertical coordinate. For every $(i,j)$ the two products
have difference of rank $\rk(T-I)$ into the copy at
$(i,j+m)$. Again the targets are distinct. This proves the
second identity.

By \eqref{eq:powerlower} any commuting competitors satisfy
\begin{equation}\label{eq:sumlower}
 \eta_A+\eta_B\ge\frac{\rho}{2m}.
\end{equation}
Conversely replace all $T_j$ by $I$, leaving $B$ fixed.
The resulting pair consists of two commuting shifts.
This changes $A$ by rank $m\rk(T-I)$, giving equality in
\eqref{eq:sumlower}.
\end{proof}

\subsection{Field-independent examples and exact optima}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
Take $q=2$ and
\[
 T=\begin{pmatrix}0&-1\\1&1\end{pmatrix}.
\]
Both $T$ and $T-I$ have determinant one over every field.
Thus $\rho=1$ and $n=4m^2$. By Proposition~\ref{prop:shift}
and \eqref{eq:sumlower}, at least one change has normalized
rank at least $1/(4m)$. This proves the first assertion.

For permutation inputs take $T$ a cyclic permutation on
$q\ge2$ basis vectors. Its fixed space consists of vectors
with all coordinates equal, in every characteristic. Hence
$\rho=1-1/q$. The operators $A,B$ permute the union of the
chosen bases in the copies of $E$. Equation \eqref{eq:sumlower}
gives
\[
 R(A,B)\ge \frac{\rho}{4m}
       =\frac{\sqrt{1-1/q}}4\sqrt{\Delta}.
\]
Let both $q$ and $m$ tend to infinity. No condition was imposed
on the competitor beyond commutation.
\end{proof}

\begin{cor}[Balanced copies]\label{cor:balanced}
For the pair
\[
 A_*=A\oplus B,\qquad B_*=B\oplus A
\]
built from Proposition~\ref{prop:shift}, the minimum of the
larger change is exactly $\rho/(4m)$. This is true over
arbitrary commuting competitors, and an invertible pair
attains the minimum. In particular there are pairs of size
$8m^2$ over every field with
\[
 R(A_*,B_*)=\frac14\sqrt{d_{8m^2}(A_*B_*,B_*A_*)}.
\]
\end{cor}

\begin{proof}
The two normalized product distances of
Proposition~\ref{prop:shift} do not change under this direct
sum. Lemma~\ref{lem:powerlower} thus gives the same lower
bound on the sum of the changes even for competitors mixing
the two summands. In the first summand correct the first
operator by deleting the nonidentity wrap maps. In the second
summand make the corresponding correction to the second
operator. Each normalized change on the direct sum is
$\rho/(4m)$. Take the displayed two-dimensional $T$ for
the final assertion.
\end{proof}

Write $R_F(\delta)$ for the supremum of $R(A,B)$ over all
sizes and all pairs over the fixed field $F$ with defect at
most $\delta$. For every $0<\delta\le1$, take
$m=\ceil{1/\sqrt\delta}$ in Theorem~\ref{thm:B}. It follows
that
\[
 R_F(\delta)\ \ge\
 \frac{\sqrt\delta}{4(1+\sqrt\delta)} .
\]
The bound holds even if the inputs are restricted to
invertible matrices. The finite correction theorem implies
$\sup_F R_F(\delta)\to0$ as $\delta\to0$. The examples attain
the best constant for the single rectangular word test, but
they do not determine the worst possible behavior of the
repair function.

\section{Further questions}

\subsection{The rate for arbitrary pairs}

The family of Section~\ref{sec:lower} shows that no bound
$o(\sqrt{\Delta})$ can hold for general pairs, even when both
inputs are invertible. Is there an absolute constant $C$ such
that every pair can be corrected at cost at most
$C\sqrt\Delta$ per matrix, preserving invertibility when
requested? A weaker question is whether there is any exponent
$\alpha>0$ for which an absolute bound $C\Delta^\alpha$
holds. The permutation results of \cite{BM} supply a related
precedent with a different distance and a different target
class.

Two sources of loss in the proof are distinct. The domain
$\W_t$ charges every ordered position of a commutator in a
two-dimensional region. Even with favorable kernels this
gives the balance between $L^2\Delta$ and $1/L$ in
Proposition~\ref{prop:ratefree}. Separately, the powers used
to split off a primary part arise from a succession of
doublings. Improving the power selection alone would leave
the first loss.

\subsection{More variables}

In two variables, an equation coprime to the curve equation
forces a finite quotient at their intersection. This is
the specific dimension drop used in \eqref{eq:coprime}. For
three variables two coprime equations can still leave a
curve. Even if the support is a line, the two independent
normal variables can act by commuting nilpotents over its
function field. The single decreasing sequence $C_j$ in
\eqref{eq:bottom} then has no immediate analogue giving both
the lifting argument and the count \eqref{eq:sumC}. A proof
for general triples would have to account for these
simultaneous actions or avoid the decomposition by kernels.

\subsection{One fixed operator}

For the fixed-coordinate problem, Proposition~\ref{prop:fixed}
bounds the change for an invertible second operator by a cubic
function of the degree of the minimal polynomial times the
commutator rank. For distinct irreducible factors the linear
dependence on degree in \cite{C82} and the simple-spectrum
example point to a more precise question. Does a bound linear
in the degree suffice for all multiplicity patterns, with the
second operator kept invertible? The estimate in
Proposition~\ref{prop:fixed} first encloses the commutator
image in a direct summand and then adjusts the induced maps
on the simple quotients. Either operation can overestimate
the cost of a simultaneous change.

\end{document}